\pdftrailerid{}
\documentclass[12pt,oneside]{article}
\usepackage[paperwidth=7.5in,paperheight=10in,textwidth=5.42in,textheight=7.86in,centering,headheight=16pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,microtype,xcolor}
\definecolor{ink}{RGB}{20,62,87}
\definecolor{sea}{RGB}{4,97,92}
\usepackage[unicode,colorlinks=true,linkcolor=ink,urlcolor=sea,citecolor=sea,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Universal capacity curves of sparse binary interference channels},pdfauthor={David Ganz}}
\allowdisplaybreaks[2]
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\newtheorem{theorem}[lemma]{Theorem}
\newtheorem{corollary}[lemma]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[lemma]{Example}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\hex}[1]{\href{https://hexagonmath.org/#1}{Hexagon #1}}
\title{\bfseries\color{ink}Universal capacity curves of sparse\\binary interference channels}
\author{David Ganz}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Increase the weight of one user in a binary additive interference channel from one to $1+s$, keeping all other weights equal to one. The resulting weighted sum capacity is convex, nondecreasing and 1-Lipschitz in $s$. We prove a converse up to translation and scaling. Every polynomial-time computable function on the unit interval with these properties and values in the unit interval is realized by a finite acyclic channel of depth at most two and maximum total degree three.

Binary linear codes attain the unrestricted zero-error optimum at every block length. A uniform exponential converse gives the same limiting capacity even for subexponentially small simultaneous success probabilities. We prescribe joint projections of the maximizing rates using an effectively closed relation on the slope variable. In particular, one fixed channel with quadratic capacity realizes every nonempty compact convex set of a given dimension in the unit cube as a scaled projection of an optimal face.

The proof combines a conditional entropy argument for successful messages with a finite representation of the convex conjugate by linear ranks. Adaptive subdivision controls errors uniformly at flat intervals and corners.
\end{abstract}
\tableofcontents

\section{Introduction}

In a finite interference network, a natural way to investigate tradeoffs between rates is to pay a premium for one message. If the achievable region were a polytope, the optimum would change slope only finitely often as the premium increased. One can ask how much more complicated this response can be when signals are bits, all receivers use the same addition law, and each transmitter and receiver together have very few connections.

We consider a channel studied by Grenfell \cite{Grenfell}. A vertex sends a vector of bits, and its receiver sees the coordinatewise sum modulo two of this vector and the vectors sent to it along incoming arrows. The goal is to decode the vertex's own message. Write $r_i$ for the rates, in bits per channel use. For a distinguished vertex $H$ let
\[
 B_s(r)=\sum_i r_i+s r_H,\qquad 0\le s\le1 .
\]
The capacity $C(s)$ for this objective is a support function along a line of weights. Since a single rate is between zero and one, $C$ is convex, nondecreasing and 1-Lipschitz. In the next theorem these simple observations are the only shape restrictions.

\begin{theorem}[Capacity curve]\label{th:main}
Let $f:[0,1]\to[0,1]$ be convex, nondecreasing and $1$-Lipschitz. Assume a dyadic approximation to $f$ on dyadic inputs with error at most $2^{-n}$ can be computed in time polynomial in $n$ and the input length. There is a finite directed acyclic graph, with every directed path of length at most two and maximum total degree three, for which
\begin{equation}\label{eq:cap}
              C(s)=A+f(s)/b\qquad(0\le s\le1)
\end{equation}
with positive integers $A,b$. This holds simultaneously for linear zero error, unrestricted zero error, vanishing error and subexponential success as specified in Section~\ref{sec:model}.

For every positive block length the unrestricted zero-error maximum of $B_s$ is attained by a binary linear code. Moreover a constant $K<\infty$, independent of $s$ and block length $m$, satisfies
\begin{equation}\label{eq:sc}
       B_s(\ell)\le m C(s)+K\log_2(1/\pi)
\end{equation}
for every code with message lengths $\ell_i$ in bits and simultaneous success probability $\pi>0$. The graph and constants can be constructed from the evaluation algorithm supplied with a polynomial time bound.
\end{theorem}

Thus a fixed positive excess $\delta$ in the weighted rate forces simultaneous success at most $2^{-m\delta/K}$. The result concerns the indicated objectives, and gives no general equivalence of the four \emph{regions}. Even a smooth capacity on this line leaves great freedom in the maximizing rates.

\subsection{Prescribing maximizing rates}

Let
\[
 D(x)=\max_{0\le s\le1}(sx-f(s)),\qquad
 I_s=\{x\in[0,1]:sx-D(x)=f(s)\}.
\]
The first function is a restricted convex conjugate. The second set consists of the slopes in $[0,1]$ of lines supporting $f$ from below at $s$. It is a nonempty compact interval, including at the endpoints. At an interior point of differentiability it is the singleton $\{f'(s)\}$. At an interior corner it is the interval between the two one-sided derivatives. The endpoint convention is important for objectives with zero bonus.

An effectively closed subset of a cube is given here by an enumeration of open rational boxes whose union, relative to the cube, is its complement. For background on computable analysis see \cite{Weihrauch}. Write $P_x=\{u:(x,u)\in P\}$ for a section.

\begin{theorem}[Prescribed optimal projections]\label{th:faces}
Let $k\ge0$ and let $P\subset[0,1]\times[0,1]^k$ be effectively closed. Under the hypotheses of Theorem~\ref{th:main}, the graph can be chosen, with additional distinguished users $Z_0,\ldots,Z_k$, to satisfy
\begin{equation}\label{eq:upper}
 C(s)\le A+f(s)/b .
\end{equation}
The same actual capacity $C(s)$ works in all four models. The finite-length optimality and inequality~\eqref{eq:sc} hold for this actual capacity. For each model separately,
\begin{equation}\label{eq:proj}
\begin{aligned}
 &\{b(r_{Z_0},\ldots,r_{Z_k}): B_s(r)=A+f(s)/b\}\\
 &\hspace{15mm}=\operatorname{conv}\{(x,u):x\in I_s,\ u\in P_x\},
\end{aligned}
\end{equation}
where the left side uses rates in the indicated limiting region. The convex hull of the empty set is empty. The construction is effective from the given inputs and a complement enumeration.

In particular, if each $P_x$ is nonempty then equality holds in~\eqref{eq:upper} for every $s$. In that case~\eqref{eq:proj} describes the indicated projection of the entire maximizing face.
\end{theorem}

The theorem allows the prescribed relation to be empty. This is useful for separating the question of contact with a known upper curve from that of approximating the actual capacity. Theorem~\ref{th:main} follows by taking the full relation, with no additional coordinates needed. In~\eqref{eq:proj} the rate $r_{Z_0}$ reads a slope from a copy user. The vertex $H$ carrying the bonus is separate. This distinction avoids an unjustified uniqueness assertion for the bonus rate at $s=0$.

\begin{example}[Two incompatible choices at a corner]
Take $f(s)=\max(0,s-1/2)$ and $P$ the graph of $x\mapsto x^2$. Below the corner the scaled pair is $(0,0)$, and above the corner it is $(1,1)$. At $s=1/2$ the possible pairs are exactly
\[
                0\le x\le1,\qquad x^2\le u\le x .
\]
Indeed $I_{1/2}=[0,1]$, and convex combinations of $(x,x^2)$ give that region by Jensen's inequality and interpolation with the endpoint chord. Thus prescribing only the capacity and its one-sided slopes would miss even the dimension of the projected set at the transition.
\end{example}

\subsection{Context and distinction from earlier results}

The starting point for the channel part is Grenfell's result \cite[Theorems 1 and 2]{Grenfell} that a prescribed integer linear objective on binary subspace ranks can be converted to an unrestricted sum-capacity problem, with an exact fixed-length statement at zero error. Grenfell also obtains a graph for each number of rank variables whose sum-optimal face recovers the binary rank region. His inverse argument uses the entropic polynomial Freiman--Ruzsa theorem of Gowers, Green, Manners and Tao \cite{GGMT}. We use this same inverse theorem. Our channel construction imposes a uniform degree and depth bound and converts a whole interval of objectives using a single bonus user. We also require estimates on rare successful sets. Their joint message distributions need not be product measures, an issue that is absent in an analysis of independent zero-error inputs.

For the geometric part we use Chen's finite system of inequalities for linear ranks \cite[Section 2, Lemmas 2 and A]{Chen}. Chen's compact universality theorem realizes effectively closed convex sets by projections of faces of rank sections. A direct application to the graph of a convex conjugate would leave two issues. First, optimizing a secondary functional inside one face need not give an exposed face of the full region. Second, a finite penalty for leaving that face must work simultaneously for all the bonus values and remain effective. We construct that penalty using adaptive intervals and an estimate on the variation of a convex function on a sublevel set. This argument applies even when the curvature has atoms or vanishes on an interval.

The author's earlier rank constructions \cite{Ranks,Receiver} and Chen's work furnish a context for prescribing optimizing sets. In \cite{Receiver} a single receiver price selects effectively closed convex sets in a closed vector-linear index-coding region over fields of characteristic different from two. Here the alphabet is binary, the channel decodes through additive interference, and arbitrary encoders and decoders are allowed. The input from earlier rank programming used below is the explicit finite template of \cite{Chen}. In particular we do not assume any transfer from a linear index-coding result to nonlinear channel codes.

There are extensive connections between information inequalities, coding and representable rank functions. For rank inequalities and rate regions see \cite{DFZrank,DFZrate,CG,Sun}. The distinction between linear and unrestricted codes is essential in view of separations in network coding \cite{DFZ,BKL}. Topological interference management and index coding are related in \cite{Jafar}, and an additive-combinatorial approach to degrees of freedom appears in \cite{Stotz}. These are different communication models. For the relationship between strong converses and additional communication see \cite{KK}. Our exponent is a direct estimate on a specified family of networks, requiring neither feedback nor cooperation.

Computability questions for rank inequalities and networks occur in \cite{ChenBag,Ranks,GrenfellHalf,GrenfellZ}. Below, even one quadratic capacity curve can coexist with noncomputable information in its maximizing rates. We distinguish this from the general approximation question in \cite[Sections 7 and 9]{Grenfell}. Encoding an undecidable predicate in exact equality, a derivative, or a modulus of stability does not settle uniform approximation of the original weighted value.

\subsection{Structure of the argument}

Sections~\ref{sec:constraints}--\ref{sec:tests} prove same-length replacement near a sum constraint. Section~\ref{sec:objective} converts rank optimization to the channel and retains quantitative control of the maximizing projections. Sections~\ref{sec:adaptive}--\ref{sec:normalize} construct a single rank objective with an adjustable coefficient. The support estimate in Section~\ref{sec:penalty} is uniform in that coefficient. Section~\ref{sec:exp} extends the evaluation-time range. Sections~\ref{sec:quad}--\ref{sec:corner} treat universality on a fixed graph, stability, arithmetic of values and decision problems.

\section{Codes and limiting regions}\label{sec:model}

Let $G=(V,E)$ be a finite simple directed graph without loops. Its total degree at a vertex is the sum of the in-degree and out-degree. Its depth, for acyclic $G$, is the maximum number of arrows in a directed path. At length $m$ choose nonempty finite message sets $\mathcal M_i$ and independent uniform messages $M_i$. User $i$ sends $X_i\in\mathbb F_2^m$ depending only on $M_i$ and its allowed seeds. Its observation is
\[
                    X_i+\sum_{j:(j,i)\in E} X_j .
\]
The decoder estimates $M_i$ from this observation and its allowed seeds. The joint collection of all random seeds is independent of the messages. There is no feedback. The probability $\pi$ is that every estimate is correct. We write $\ell_i=\log_2|\mathcal M_i|$ and $r_i=\ell_i/m$. All logarithms and entropies below are in bits. We use the entropy chain rule, subadditivity and data processing in the conventions of \cite{CT}.

A binary linear zero-error code uses vector messages, linear encoders and linear decoders, with each demanded message recovered for every message tuple. It is enough to assign a subspace to each user, of dimension its message length, having trivial intersection with the sum of the incoming subspaces. Choosing bases and projecting gives the encoders and decoders. Conversely a linear zero-error encoder must be injective, and an intersection gives ambiguous observations. This uses the possibility that some users have zero-dimensional messages.

For each of the following conditions we take the set of limits of $r$ along codes with $m\to\infty$:
\begin{enumerate}
\item binary linear zero error,
\item arbitrary zero error,
\item $\pi\to1$,
\item $\pi>0$ and $-\log_2\pi=o(m)$.
\end{enumerate}
We call the fourth condition subexponential success. For a bounded number of users the third condition is equivalent to vanishing individual error probabilities by the union bound. The simultaneous requirement in the fourth condition is material. Individual successes may take place on different sets.

Each of these sets is nonempty and compact. Indeed every deterministic coding system has at most $2^m$ successful choices of one message when all the others are fixed, by counting the possible observations of its receiver. Averaging over seeds gives
\[
                 \pi\le 2^{m-\ell_i}.
\]
Thus limiting rates belong to $[0,1]^V$. A diagonal choice with increasing lengths and vanishing rate and error tolerances proves closedness. In the fourth case use the tolerance on $-\log_2(\pi)/m$. Each set is convex. For the two zero-error sets one may repeat independent blocks and use rational time sharing, taking limits for arbitrary proportions. The same argument works for subexponential success because normalized negative log success is averaged. For vanishing error we give the detail below, since simply repeating very many blocks can cause the probability of error to grow.

\begin{lemma}\label{lem:block}
A limiting rate vector with vanishing error can be approached with vanishing error at every sufficiently large length. Consequently the vanishing-error region is convex.
\end{lemma}

\begin{proof}
Fix a block of length $m$ and error at most $\epsilon$, with $0<\epsilon<1/64$, fixing all seeds favorably. Use $N$ copies of it. For each message alphabet of size $q>1$ choose a code in that alphabet of length $N$ with minimum Hamming distance greater than $2\lfloor\sqrt\epsilon N\rfloor$. Greedily selecting words and removing the balls of radius $2\lfloor\sqrt\epsilon N\rfloor$ gives cardinality at least
\[
 q^N\,2^{-N h_2(2\sqrt\epsilon)}q^{-2\sqrt\epsilon N},
\]
where $h_2$ is binary entropy. This follows from the binomial bound for the number of subsets of size at most $2\sqrt\epsilon N$. For $q=1$ keep the unique word. This is the usual Gilbert packing argument \cite{Gilbert}.

Independently permute each alphabet at each user and position, with the decoder applying the inverse permutation after the inner decoding. For any fixed tuple of outer words the permuted messages are independent and uniform across users and positions under the random permutations. Hence the fraction of positions with any inner error exceeds $\sqrt\epsilon$ with probability tending to zero as $N$ grows, by the law of large numbers. On the complementary event all users' outer words are recovered by distance decoding. Average over the uniform outer messages and fix the permutations. The rate loss per user is at most
\[
            2\sqrt\epsilon\,\ell_i/m+h_2(2\sqrt\epsilon)/m .
\]
One may choose subsets of the greedy codes if needed. Padding the last incomplete inner block by idle positions works for all large lengths. Apply this construction to a sequence of inner codes with errors tending to zero, passing to successive length ranges with increasing accuracies. Each target vector is then achieved along all sufficiently large lengths in the limiting sense. Concatenate two such sequences at the desired proportions and bound the new error by the sum of the two errors.
\end{proof}

For each region $C(s)$ denotes its maximum of $B_s$. We will establish agreement of the four functions for the constructed graphs. The support description immediately gives the three shape constraints in the introduction, also for arbitrary graphs. We recall the finite-dimensional convex facts used here from \cite{Rockafellar}. The restricted conjugate $D$ is convex, nondecreasing and 1-Lipschitz as a supremum of affine functions with slopes in $[0,1]$. The existence of supporting slopes of $f$ in that interval follows by taking the left and right secant limits. Hence
\[
                f(s)=\max_{0\le x\le1}\{sx-D(x)\}. \tag{D1}
\]
We will first approximate the graph of $D$ using linear ranks, then use this equality to recover the desired support values.

\section{Constraint graphs and their local entropy budgets}\label{sec:constraints}

We first prove a stability statement at the original block length. An intermediate class of graphs allows more constraints than are needed to realize a linear objective. The generality clarifies what information about the auxiliary rates is recovered. A copy of a variable is a separate transmitter--receiver pair with its own independent message. In particular, no transmitter has access to the message of another copy.

\subsection{The graph associated with a list of constraints}

The variables $A,B,\ldots$ represent subspaces of the common binary ambient space. Give each variable a cyclic list of at least three copy users. At each consecutive pair $X,Y$ give a new sink interference $X+Y$. To test a signal $Z$ against that variable, add it to the interference of one fresh such sink. Each sink has its own message. Use any finite list of the following constraints.

\begin{itemize}
\item For $A\subseteq B$ test a copy of $A$ against $B$.
\item For $A\cap B=0$ draw an arrow from a copy of $A$ to a copy of $B$.
\item For $R\subseteq A+B$ introduce a pair $P\to Q$. Test $P$ against $A$ and $Q$ against $B$. Add a sink with interference $P+Q+X$, where $X$ is a copy of $R$.
\item For $A=\mathbb F_2^m$ test a new transmitter with no incoming arrow against $A$.
\end{itemize}

Use a different copy for every extra incidence and distinct transmitters within every sum. Lengthen lists as needed. Call the sinks on lists cycle sinks and the others sum sinks. The bound $T$ counts all sinks plus the new transmitters in the last rule. Group each cycle sink with its first copy, each sum sink with $P,Q$, and each full-space transmitter by itself. This partitions the users. Reversing the convention on each list and grouping with the second copy instead also gives a partition.

A test against a variable uses a fresh sink position on that variable's cycle. The sink has no outgoing arrows. A copy has two outgoing arrows to cycle sinks and can support one more incident edge in either direction. Both $P$ and $Q$ have total degree three. Each arrow between two nonsinks uses fresh endpoints, so these arrows form a matching. This proves acyclicity and the two claimed bounds on degree and depth.

For an exact feasible assignment, a copy of a variable sends all vectors of its subspace. Two users joined by a disjointness arrow then decode because their signals have a unique decomposition. At a sum test, $P$ sends on $A$ and $Q$ sends on a complement of $A\cap B$ in $B$. At the full-space test the new transmitter uses the whole ambient space. Each sink fills a complement of its interference space. All these choices are linear and the grouped lengths sum to $m$ in every group. We will need a quantitative converse even for constraints which have no solution.

\subsection{Replacement at fixed length}

\begin{theorem}\label{th:repl}
Fix any constraint graph as above and a code with probability of simultaneous success at least $\pi>0$. Put

\[
 t=\log(1/\pi),\qquad D=mT-\sum_i\ell_i,\qquad E=D+11t.
\]

Then $D\ge-10t$. There is a vector $v$ in the convex hull of the message length vectors of binary linear zero-error codes of the \textbf{same length} $m$ with

\[
 \|\ell-v\|_\infty\le CE,\qquad C=10^8. \tag{E1}
\]

This constant is independent of graph size. An individual linear code works with one extra bit of tolerance per coordinate, with no extra tolerance for copy users. If $CE<1$, the constraints have an exact solution at this length and a linear code attains $mT$ exactly.

\end{theorem}
The conclusion on exact feasibility applies to the original list of constraints. The close code at arbitrary deficit need not satisfy that list, since the requested containment and disjointness tests then have small rank errors. Those errors can be absorbed by lowering some users' message lengths.

\begin{corollary}\label{cor:distance}
For the closed linear rate region $\mathcal L$ of this graph and $r=\ell/m$ one has

\[
 \frac tm\ge\frac1{11}\left(\sum_i r_i-T+
          \frac{\operatorname{dist}_\infty(r,\mathcal L)}C\right). \tag{E2}
\]

On the sum hyperplane $\sum_i r_i=T$ all four limiting rate sets coincide.
\end{corollary}
\begin{proof}
Every same-length linear vector divided by $m$ is in $\mathcal L$ by repetition. The region is convex by time sharing, hence contains $v/m$. Substitute $E$ in (E1) and rearrange. For any convergent sequence with $t=o(m)$ and limiting sum $T$ the distance tends to zero.
\end{proof}

Even a helper who can select among $2^a$ coding systems after seeing the messages only changes $t$ to $t+a$ in this argument. The successful messages lie in the union of the successful sets for those systems. One fixed system therefore succeeds with probability at least $2^{-a}\pi$.

\subsection{A successful set and its projections}

We prove Theorem~\ref{th:repl} in stages. We write $X$ both for a signal and for the user that produced it, using $\ell_X$ for its message length. To avoid ambiguity, the rate user denoted by $H$ in the main theorem is absent in this section. Here $H(\cdot)$ denotes Shannon entropy.

Fix seeds attaining success at least $\pi$. Use first the uniform law on successful message tuples, and later other laws supported on such tuples. For any such law on messages $M$ put

\[
 k(S)=\sum_{i\in S}\ell_i-H(M_S),\qquad z=k(\text{all}). \tag{E3}
\]

Initially $z\le t$. For a collection of subsets of multiplicity at most $a$ per user, $\sum_S k(S)\le az$. Indeed in a fixed order each increment $\ell_i-H(M_i\mid M_{\text{earlier in }S})$ is nonnegative and bounded by its counterpart using all earlier messages.

For each group $s$ let $S_s$ consist of the sink and its ancestors, or the singleton for a full-space transmitter. A user belongs to at most ten sets by degree three and depth two. Put $k_s=k(S_s)$. Functions of disjoint message subsets in $S_s$ have mutual information at most $k_s$ by the length bounds. For $U\subseteq S_s$, the signal tuple $X_U$ has entropy at least $\sum_{i\in U}\ell_i-k_s$, even given the other messages in $S_s$. Indeed, together with those messages the signals determine every observation there, hence all messages in that ancestor set.

In particular this argument does not require that the original encoder be injective on all messages. On every successful tuple the decoding relations are pointwise identities. For a set of ancestors, all information needed to invoke these relations is present. The multiplicity bound of ten follows by counting vertices of the underlying undirected graph at distance at most two from a given user, including the user itself. A full-space group is centered on the transmitter and every other group on its sink. All centers are distinct.

\subsection{Entropy of a partial interference sum}

At a sink with interference $Z$ let $Z'$ sum any subcollection of interfering signals. Then

\[
                     H(Z')\le m-\ell_s+k_s. \tag{E4}
\]

The observation determines the sink message and then $Z$. If $U$ consists of the omitted interferers, conditioning further on $M_U$ in $H(Z\mid M_s)$ gives $H(Z'\mid M_s,M_U)$. The cost $\ell_s-H(M_s)+I(Z';M_s,M_U)$ is at most $k_s$ by bounding $H(M_s,M_U)$ by $H(M_s)+\sum_{i\in U}\ell_i$ and using the length bounds on the remaining messages.

Here is the deficit calculation explicitly. For fixed distinct interfering users not omitted, collect their messages into $M_V$. Then
\[
\begin{aligned}
 I(Z';M_s,M_U)&\le I(M_V;M_s,M_U)\\
 &\le H(M_s)+\sum_{i\in U\cup V}\ell_i-H(M_s,M_U,M_V).
\end{aligned}
\]
Adding $\ell_s-H(M_s)$ gives $k(\{s\}\cup U\cup V)\le k_s$. This is why an extra loss of $k_s$ in (E4) is unnecessary.

\subsection{Budgets in two directions}

Write $d_s=m-\sum_{i\text{ grouped at }s}\ell_i$. Then

\[
 \epsilon_s=d_s+k_s\ge0,\qquad\sum_s\epsilon_s\le D+10z. \tag{E5}
\]

Indeed the observation with the other messages in $S_s$ given determines the entire group. For a cycle sink recover its own message, then the grouped copy signal and use the known incoming signal of the copy. For a sum sink recover its own message, then $P+Q$, which decodes the message at $Q$, hence gives $P$ and its message. The singleton case is direct. The same argument gives reversed budgets $\epsilon'_s$. For a cycle with first and second copy $X,Y$, (E4) gives

\[
 H(X+Y)\le\ell_X+\epsilon_s=\ell_Y+\epsilon'_s .
\]

In particular $D\ge-10t$ and $E\ge t$.

\section{Recovering subspaces under simultaneous success}\label{sec:law}

There is an obstacle to applying an inverse theorem to consecutive copies. Their signals need not be independent under the uniform successful law. Even when mutual information is small compared with the block length, one cannot simply replace a pair by its independent coupling and retain an entropy estimate of the required precision. We instead make independent draws \emph{inside} conditional distributions. A second conditioning will put all the resulting candidate subspaces in force at the same time.

\subsection{Conditional self-doubling}

Start under the uniform success law. At each ordered consecutive pair take $X_1,X_2$ independent conditional copies of $X$ given $Y$. Since $X_1+Y,X_2+Y$ determine $X_1+X_2$ and retain at least $H(Y\mid X_1,X_2)$ bits given that sum,

\[
 H(X_1+X_2)\le 2H(X+Y)-H(Y)+2I(X;Y).
\]

Here $I(Y;X_1,X_2)\le 2I(X;Y)$ by conditional independence. For the conditional law $X\mid Y=y$ let $a_X(y)$ be the entropy of the sum of two independent draws minus the entropy of one draw. As $H(Y)\ge\ell_Y-k_s$ and $H(X\mid Y)\ge\ell_X-k_s$,

\[
 \mathbb E a_X(Y)\le\epsilon_s+\epsilon'_s+4k_s,\qquad
 \sum_X\mathbb E a_X(Y)\le2D+60t . \tag{E6}
\]

The sum uses each copy once as first member.

For the first inequality, if $A_i=X_i+Y$, then $A_1+A_2=X_1+X_2$ and
\[
 H(A_1,A_2\mid A_1+A_2)\ge H(A_1,A_2\mid X_1,X_2)=H(Y\mid X_1,X_2).
\]
The two individual entropies of $A_i$ add to $2H(X+Y)$. Subtracting the previous lower bound gives the stated estimate. Conditioning the sum $X_1+X_2$ on $Y$ gives precisely the first term in the averaged doubling difference. In particular the factor of four before $k_s$ in (E6) covers one entropy loss from $Y$, one from $X$ given $Y$, and two mutual information terms. The single global quantity $t$ thus controls the total loss even for very long lists.

\subsection{The inverse theorem}

For laws $F_1,F_2$ on a finite binary vector space set
\[
 d[F_1,F_2]=H(U_1+U_2)-\tfrac12 H(U_1)-\tfrac12 H(U_2),
\]
using independent variables with these laws. See \cite{Tao,GGMT} for this entropy formulation of additive structure. The characteristic-two inverse theorem \cite[Theorem 1.8]{GGMT} gives a subgroup $V$ with
\[
 d[F_1,U_V]+d[F_2,U_V]\le11d[F_1,F_2],
\]
where $U_V$ is uniform on $V$. In the binary group all subgroups are subspaces.

By this theorem applied with the same law $F=X\mid Y=y$ as both inputs, there is a subspace $V_X(y)$ whose uniform law has entropic Ruzsa distance at most $11a_X(y)$ from $F$. This distance equals

\[
 H(F\bmod V_X(y))+\tfrac12(\dim V_X(y)-H(F))
\]

and dominates half the absolute entropy difference. Thus both quotient entropy and absolute entropy difference are at most $22a_X(y)$.

Indeed adding a uniform subspace element preserves the coset and makes the law uniform inside it. Also the sum of independent variables has entropy at least either input entropy, by conditioning on the other input. These observations give both estimates, with room in the constants.

\subsection{A single law for all lists}

For every copy sample a new variable $S_X$ according to the law of its next copy $Y$ conditional on this $X$, independently over copies given the messages. Let $S$ collect the new variables. Then

\[
 I(M;S)\le\sum_X I(X;S_X)=\sum_X I(X;Y)\le10t .
\]

Condition the message law on all of $S$. In each resulting law, write $z$ for its new deficit, $V_X=V_X(S_X)$ and $h_X=H(X\bmod V_X)$ for the new quotient entropy. The mean of $z$ is at most $11t$. In expectation $h_X$ is bounded by $22\mathbb E a_X(Y)$ since further conditioning decreases average entropy. Also $\mathbb E|\ell_X-\dim V_X|\le k_s^{\rm old}+22\mathbb E a_X(Y)$ by the original conditional entropy bound. Consequently there exists a single choice of $S$ for which

\[
 \begin{aligned}B_0&=D+11z+\sum_X\big(h_X+|\ell_X-\dim V_X|\big)
 \\&\le D+121t+10t+44(2D+60t)\le3000E. \end{aligned}\tag{E7}
\]

Use this law from now on. Both sums of budgets in (E5) are at most $B_0$, as are $z$ and the displayed sum over copies, since $D+10z\ge0$.

To check the selection step, the auxiliary variables have independent conditional draws given the entire message vector, so subadditivity of their joint entropy gives the first inequality for $I(M;S)$. The pair $(X,S_X)$ has exactly the joint law of $(X,Y)$ before this change. Thus the expectation of the new quotient entropy, even after conditioning on the remaining auxiliary variables, is at most the original expected quotient entropy given $S_X$ alone. The subspaces are fixed when this conditional reduction is made. Finally $\ell_X-H(X\mid Y=y)$ is nonnegative for every supported $y$. Its average is at most the old $k_s$. This gives the absolute length bound before the selection. In comparing (E7) with $3000E$, one can write $D=E-11t$ and use $0\le t\le E$, so the comparison also holds when $D$ is negative.

\subsection{Consolidating a cyclic list}

We can use one space for each list. For consecutive copies, conditioning on the two residues gives

\[
 H(X+Y)\ge\ell_X+\ell_Y-k_s-h_X-h_Y-\dim(V_X\cap V_Y).
\]

Indeed the sum and residues leave a fiber of size at most $2^{\dim(V_X\cap V_Y)}$. Comparing with (E4), the quantity $\dim V_Y-\dim(V_X\cap V_Y)$ is bounded by $\epsilon_s+k_s+h_X+h_Y+|\dim V_Y-\ell_Y|$. Sum along the list, using $\sum k_s\le10z\le10B_0$. This costs at most $14B_0$ in each direction. Directed dimension loss $\dim U-\dim(U\cap V)$ obeys the triangle inequality by intersecting first with an intermediate space. Choose any one $V_X$ as the representative $A$ of the list. Every copy in that list therefore satisfies, with $L=20B_0$,

\[
            H(X\bmod A)\le L,\qquad |\ell_X-\dim A|\le L. \tag{E8}
\]

Here changing the quotient costs at most $\dim V_X-\dim(V_X\cap A)$. Also $z,\epsilon_s,\epsilon'_s\le L$.

In this step, one may travel from any copy to the chosen representative by following predecessors around the cycle. The total of the bounds on $\dim V_Y-\dim(V_X\cap V_Y)$ controls every such path. It also controls the reverse dimension losses, either by traveling the other way around the directed cycle or by telescoping dimension differences around a full turn. No factor proportional to the number of copies occurs.

\section{Containment tests and the auxiliary rate polygon}\label{sec:tests}
\subsection{Tests against one list}

Any signal $Y$ tested against $A$ satisfies $H(Y\bmod A)\le5L$. Indeed, for a copy $X$ at the test, (E4) gives $H(X+Y)\le\ell_X+L$. Conversely the residue of $X+Y$ has entropy at least $H(Y\bmod A)-L$, and given this residue and $Y$ the entropy of the sum is at least $H(X)-2L$ by (E8) and $I(X;Y)\le z$. Use $H(X)\ge\ell_X-L$.

For a copy $X$ of $R$ and any subspace $U$,

\[
 H(X\bmod U)\ge\dim R-\dim(R\cap U)-3L.
\]

Indeed the pair of residues modulo $R,U$ leaves at most $\dim(R\cap U)$ bits unspecified. Thus inclusion defects are at most $8L$. A full-space test gives $m-\dim A\le7L$ since the transmitter has length at least $m-L$ by (E5). On a disjointness arrow the sum determines both messages. Its entropy is at most $\dim(A+B)+2L$ by (E8), hence the intersection has dimension at most $5L$.

For clarity, write $\bar X,\bar Y$ for residues modulo $A$. The sum residue satisfies $H(\bar X+\bar Y)\ge H(\bar Y)-H(\bar X)$. Further,
\[
 H(X+Y\mid\bar X+\bar Y)\ge H(X\mid Y,\bar X)
 \ge H(X)-I(X;Y)-H(\bar X).
\]
Together with (E8) these give the bound $5L$. In the full-space case the signal entropy is at least $\ell_Y-z$, so its quotient estimate gives $m-\dim A\le7L$. On a disjointness arrow the entropy lower bound for the sum follows since the receiver can recover its message, subtract its own signal, and leave the signal of its predecessor, which has no incoming edges. Thus $H(X+Y)\ge \ell_X+\ell_Y-z$.

\subsection{Testing against a sum}

Consider now one sum test. Use $a,b$ for the dimensions of $A,B$, $K=A\cap B$, $c=\dim K$, $p=\ell_P$, $q=\ell_Q$, $Z=P+Q$, and $X$ for the copy of $R$. We have

\[
 p+q-L\le H(Z)\le p+q,\qquad H(X+Z)\le p+q+L
\]

by decoding $P,Q$ and by (E4). Therefore $I(X;X+Z)\le3L$ since $H(Z\mid X)\ge H(Z)-z$. For every $U$,

\[
 H(X\bmod U)\le H(Z\bmod U)+3L. \tag{E9}
\]

Indeed given $X+Z$ either residue determines the other. Taking $U=A+B$, the tested signals have joint residue entropy at most $10L$, giving $\dim R-\dim R'\le16L$ for $R'=R\cap(A+B)$.

The argument for (E9) can be written
\[
 H(X\bmod U)\le I(X;X+Z)+H(X\bmod U\mid X+Z)
 \le 3L+H(Z\bmod U).
\]
The last inequality uses translation by a known coset. Up to this point we have obtained all the approximate subspace constraints needed for prescribing a rank objective. To establish replacement of \emph{every} user we must also preserve the two individual message lengths.

\subsection{Individual and joint bounds for the pair}

Put

\[
 r_A=\dim((R'+B)/B),\quad r_B=\dim((R'+A)/A),\quad
 r_K=\dim(R'\cap K).
\]

By (E9) and the residue lower bound, $H(Z\bmod B)\ge r_A-6L$ and similarly for $A$. Since $Q$ has residue entropy at most $5L$ modulo $B$, and similarly $P$ modulo $A$,

\[
 r_A-11L\le p\le a+6L,\qquad r_B-11L\le q\le b+6L,
 \qquad p+q\le a+b-c+11L. \tag{E10}
\]

For the total lower bound, $Z\bmod K$ determines both residues modulo $A,B$. These in turn determine $(P\bmod B,Q\bmod A)$ given the two small residues of $Q,P$. Hence

\[
 H(Z\bmod K)\ge H(P\bmod B)+H(Q\bmod A)-11L
 \ge r_A+r_B-33L.
\]

Furthermore

\[
 \begin{aligned}H(Z\mid Z\bmod K)&\ge H(X\mid X+Z,X\bmod K)\\
 &\ge H(X\mid X\bmod K)-3L\ge r_K-6L .\end{aligned}
\]

The first step uses that $X+Z,X\bmod K$ determine $Z\bmod K$. The last uses $H(X\bmod K)\le H(X\bmod R)+\dim R-r_K$ and (E8). Thus

\[
                    p+q\ge r_A+r_B+r_K-39L. \tag{E11}
\]

\subsection{The integral polygon of possible pairs}

For each sum test consider the polygon

\[
 r_A\le p'\le a,\quad r_B\le q'\le b,\quad
 r_A+r_B+r_K\le p'+q'\le a+b-c. \tag{E12}
\]

It is nonempty since $r_A\le a-c$, $r_B\le b-c$, $r_K\le c$. By (E10) and (E11) first clip the two lengths to their intervals, moving each by at most $11L$, then correct their sum within these intervals by at most $61L$ in total. Thus we have a point of (E12) with each coordinate within $72L$ of the desired value.

Every integer point is realized by disjoint spaces $P'\subseteq A,Q'\subseteq B$ of those dimensions with $R'\subseteq P'+Q'$. Indeed choose private complements $A_0,B_0$ to $K$, so $A+B=A_0\oplus B_0\oplus K$. The dimensions assigned to the common space on each side can be chosen in

\[
 [\max(0,p'-a+c),p'-r_A],\qquad
 [\max(0,q'-b+c),q'-r_B]
\]

with sum between $r_K$ and $c$. The lower endpoints sum to at most $c$ by the upper bounds in (E12), and the upper endpoints sum to at least $r_K$. Choose disjoint pieces of $K$ of those dimensions jointly containing $R'\cap K$. In the private complements take subspaces of the remaining dimensions containing the projections of $R'$. On the projection of $R'$ to $A_0\oplus B_0$, a linear section back to $R'$ specifies a $K$ component. Extend that linear map to $A_0\oplus B_0$ and take the graphs of its two restrictions on the private subspaces. Adding the two chosen common pieces on their respective sides gives exactly the required spaces.

Every real point of (E12) is a convex combination of integer points with each coordinate and the sum within one bit of the real values. Impose the floor and ceiling of each of these three quantities as further bounds. Every vertex of the resulting bounded polygon is integral by the three possible boundary directions. Use these combinations independently over the sum tests.

\subsection{Proof of Theorem~\ref{th:repl}}

For each integer selection put the copies on their representative spaces. On each disjointness arrow trim the receiving copy to a complement to the intersection, losing at most $5L$. Each full-space transmitter uses the whole space. Use the selected pair spaces at $P,Q$. Every sink sends on a complement to the following conservative interference space.

\begin{itemize}
\item At a cycle sink take the entire representative space plus the tested space if present, using untrimmed copies. This has dimension between $\dim A$ and $\dim A+8L$ for a sink on the list of $A$, by the three types of tests.
\item At a sum sink take $P'+Q'+R$, of dimension between $p'+q'$ and $p'+q'+16L$ by containment of $R'$.
\end{itemize}

Each user now decodes by linear projection. For a cycle sink its original length is within $L$ of $m-\ell_X$ since $-k_s\le d_s\le\epsilon_s$. Similarly a sum sink is within $L$ of $m-p-q$. Here $k_s\le z$. Consequently the averaged lengths differ from the original ones by at most $200L$ in every coordinate. For an individual selection add at most one bit by the floor and ceiling construction, only at pair users and sum sinks. Inequality (E7) gives $200L\le CE$. If $CE<1$ all the constraint defects vanish by integrality. Then no trimming or extra interference dimension is needed and each group's linear lengths sum to $m$. This proves Theorem~\ref{th:repl}.

\section{From one rank objective to a sparse channel}\label{sec:objective}

\subsection{Rank sections}

Fix $n\ge 1$ and write $[n]=\{1,\ldots,n\}$. For each $m\ge1$, let $\mathcal D_m$ consist of the rank vectors of $n$ subspaces spanning $\mathbb F_2^m$, with $d_S$ the dimension of the sum over each nonempty $S$. Write $\mathcal B$ for the closure of all $d/m$. By direct sums and repetition this is precisely the section of the closed conic hull with total rank one. Explicitly,
\[
 \mathcal B=\overline{\bigcup_{m\ge1}\{d/m:d\in\mathcal D_m\}} . \tag{R1}
\]
It is compact.

Indeed normalizing a finite conic combination by its total rank gives a convex combination of normalized vectors. Terms of zero total rank contribute nothing. Conversely one approximates convex weights by direct sums of repeated arrangements, adjusting the numbers of repetitions for their different dimensions. The coordinates of every normalized rank vector lie in $[0,1]$. All subspaces in this section are over $\mathbb F_2$.

\begin{theorem}[Transfer at each length]\label{th:transfer}

For any integer linear form $L(d)=\sum_S l_S d_S$ and any coordinate $X$, there is a graph of depth at most two and maximum total degree three with a user $H$, a designated copy for each rank coordinate, a positive integer $A$ and a constant $K$ such that at every length $m$ and every $s\in[0,1]$, a code of simultaneous success at least $\pi>0$ satisfies
\[
 B_s(\ell)\le mA+\max_{d\in\mathcal D_m}\{L(d)+s d_X\}
                        +K\log_2(1/\pi).                           \tag{R2}
\]
For each $d\in\mathcal D_m$ a binary linear zero-error code realizes $mA+L(d)+s d_X$, with $H$ of length $d_X$ and the designated copies of lengths $d_S$.

Consequently the limiting maximum is $A+\max_{r\in\mathcal B}(L(r)+s r_X)$. Every optimizer, even with subexponential success, has the designated rates of some maximizing rank vector $r$, with rate at $H$ at most $r_X$. Conversely every maximizing rank vector can be realized in the linear region, with equality at $H$.

\end{theorem}

We give the construction with explicit penalties. It is important that the integer objective may have large coefficients of both signs while the coefficient of the extra term $s d_X$ is exactly one. The graph size is unrestricted.

\subsection{The core}

Use the constraint construction of Section~\ref{sec:constraints}. For each $S$ use a variable $V_S$ with a cyclic list of at least three copies and a sink hearing each consecutive pair. A test against $V_S$ sends a third signal to an unused pair sink. For every nonsingleton $S$ split off one singleton and require $R=U+V$, where $R$ names $S$ and $U,V$ its two parts. Test a copy of each part against $R$. Also use the sum test, a pair $P'\to Q'$ respectively tested against $U,V$, with a new sink hearing $P',Q'$ and a copy of $R$. Test one new unconstrained transmitter against $V_{[n]}$ for fullness. Reserve distinct copies and sinks for every extra incidence, including later uses, enlarging the lists first. All sinks have their own messages. Put $T$ equal to the number of sinks plus one.

A spanning arrangement gives total length $mT$, using each sum space at every copy, $U$ and a complement of $U\cap V$ in $V$ at the pair, full space at the fullness transmitter, and complements of the interference at all sinks.

For any core code of success at least $2^{-t}$ put
\[
 D=mT-\sum_{\rm core}\ell_j,\qquad E_0=D+11t.
\]
Then $E_0\ge t$. Moreover there exists $d\in\mathcal D_m$ with
\[
             |\ell_j-d_S|\le C_* E_0
 \quad\text{at every copy of } V_S,\qquad C_*=10(n+1)10^8.        \tag{R3}
\]
Here it is important that the constant does not depend on how many spare copies we reserve. Indeed Sections~\ref{sec:law} and~\ref{sec:tests}, in particular (E7), (E8) and the estimate preceding (E10), give representative spaces with each copy length error and each inclusion, sum-containment or fullness defect bounded by $10^8 E_0$. The estimates still hold for a success lower bound since the budgets increase with $t$. For the distance
\[
 \delta(U,V)=\dim U+\dim V-2\dim(U\cap V)
\]
each required sum has error at most three such defects, one per inclusion direction for each part and one for containment of the parent in the sum. More explicitly the loss of $U+V$ modulo $R$ is at most the sum of the losses of $U,V$ modulo $R$. The distance obeys the triangle inequality by intersecting first with an intermediate space. Adding a common summand contracts it, by taking images in the quotient. Hence replacing all sums by actual sums of the representative singletons costs at most $3(n-1)10^8 E_0$ per coordinate. Add a complement of the resulting total span to the first singleton. Its size is at most $(3(n-1)+1)10^8 E_0$, proving (R3).

The distance estimate can also be seen by replacing one leaf of an iterated sum at a time. In a quotient modulo $B$, the directed loss of $U$ into $V$ becomes $\dim((U+V+B)/(V+B))$, at most $\dim((U+V)/V)$. Both directed losses therefore decrease. For a sum indexed by $S$ the number of internal additions in its expansion tree is $|S|-1$. This is why the propagation costs only a linear factor even though we keep copies of all nonempty subsets.

\subsection{Encoding both signs and the bonus}

Use $p\ge3$ disjoint identical cores, where
\[
                   p>2(C_*+1)(1+\|l\|_1).
\]
Add the following users, with separate copies and separate tests for each unit of coefficient.

\begin{itemize}
\item For a positive unit on $S$, take sources $U_1,\ldots,U_p$ and test $U_i$ against $V_S$ in core $i$. Put a fresh sink on each adjacent pair of sources along the path.
\item For a negative unit on $S$, take $p$ sinks in order, and for each gap a fresh source heard at its two endpoints. Sink $i$ also hears one fresh copy $Y_i$ of $V_S$ in core $i$.
\item For the bonus use the positive construction on $X$ with a cycle instead of a path. Call the sources $H_i$ and put $H=H_1$.
\end{itemize}

All arrows have the required degree and depth bounds. Write $a_+,a_-$ for the numbers of positive and negative units. Set
\[
 A=pT+(p-1)a_++pa_-+p .
\]
Use the same arrangement in every core. On each added path or cycle put its sources on the specified sum space and its sinks on a complement. The tests into the cores cost nothing. The respective contributions to $B_s$ are $(p-1)m+d_S$, $pm-d_S$, and $pm+s d_X$. This proves the lifting assertion.

Check the depth bound after the additions. A positive-unit source or a bonus source sends to at most two new sinks and one cycle sink. A gap source sends to two sinks. A copy used by a negative unit has two original arrows to sinks and one new arrow to a sink. A negative-unit sink has at most two gap sources and one copy among its inputs. Reserving distinct copies for the extra arrows ensures that no directed path of length three is introduced.

\subsection{A matching calculation for unrestricted codes}

Fix all seeds at success at least $\pi=2^{-t}>0$. Each core gives a code of success at least $\pi$ in isolation, by fixing outside messages at a favorable choice and inserting their fixed offsets at the tested receivers. Use (R3) to obtain $D_i,E_i,d_i$ for each core.

Whenever one observation together with all messages outside a group recovers that group on successful tuples, the group has total length at most $m+t$. Indeed there are at most $2^m$ successful choices of group messages per fixed outside tuple. Partition each core into its pair sinks grouped with their first copies, its sum sinks grouped with their two auxiliary users, and the singleton fullness transmitter. Each group has this recovery property. At a sum sink, after decoding and subtracting the sink signal and the given copy signal, the remaining sum is the observation of $Q'$, which gives its message and hence the signal of $P'$. At any tested pair sink we can replace the grouped first copy by the external tested source, keeping the recovery property. Adding the resulting $T$ bounds gives
\[
 \ell_{U_i}\le \ell_{\rm first\ copy}+D_i+Tt
       \le d_{i,S}+(C_*+1)E_i+Tt,                                  \tag{R4}
\]
and likewise for $H_i$ with $S=X$.

For each added sink the group made of it and any one of its interfering sources also has the recovery property. This holds for a copy $Y_i$ too, since its incoming interference is given. Fix an index $i$.

\begin{itemize}
\item On a positive path match each sink to the source farther from $i$. All sources except $U_i$ are used once, bounding total length by $(p-1)(m+t)+\ell_{U_i}$.
\item On a negative path match each gap source to its endpoint farther from $i$, then match sink $i$ to $Y_i$. The added users have total length at most $p(m+t)-\ell_{Y_i}$.
\item On the cycle match every sink to the next source, or reverse the choices on the oriented arc from $1$ to $i$. The latter counts $H_1$ twice and omits $H_i$ if $i\ne1$. For $i=1$ keep the original choices. Interpolating the inequalities with coefficients $1-s,s$ bounds the weighted contribution by $p(m+t)+s\ell_{H_i}$.
\end{itemize}

Average over $i$, use (R3) and (R4), and add the core lengths $pmT-\sum_i E_i+11pt$. The resulting upper bound is
\[
 mA+\frac1p\sum_i [L(d_i)+s d_{i,X}]
              -\tfrac12\sum_i E_i+ Kt,
 \]
where
\[ K=11p+(p-1)a_++pa_-+p+(1+a_+)T.
\]
This proves (R2). At limiting equality with $t=o(m)$ each $E_i=o(m)$ and every cluster point of each $d_i/m$ maximizes the rank objective. Take all designated copies in core one and use (R3) and (R4) there. For the reverse inclusion approximate any maximizing point by spanning arrangements and pass to a convergent subsequence of the lifted rates, repeating blocks as needed. This proves Theorem~\ref{th:transfer}.

For later use the inequality before discarding nonnegative terms is
\begin{equation}\label{eq:balance}
\begin{aligned}
 B_s(\ell)+\tfrac12\sum_{i=1}^p E_i
 &\le m A+\frac1p\sum_{i=1}^p\big(L(d_i)+s d_{i,X}\big)+K t .
\end{aligned}
\end{equation}
To see precisely where the factor $1/2$ comes from, variable terms in the matchings add at most
\[
 \frac{(C_*+1)(a_++1)+C_*a_-}{p}\sum_i E_i
\]
to the average of the rank values. In the core totals a full $\sum_i E_i$ is subtracted. These estimates use only the lengths, so the different favorable choices made in isolating the cores need not be jointly compatible.

\begin{example}[A signed rank objective]
For two nonempty labels, consider $L=d_{\{1\}}+d_{\{2\}}-d_{\{1,2\}}$ and $X=\{1\}$. The core representation imposes $V_{\{1\}}+V_{\{2\}}=\mathbb F_2^m$. The objective counts the intersection plus $s$ times the dimension of the first space. Its maximum is $(1+s)m$, obtained by taking both spaces full. Thus the constructed graph has capacity $A+1+s$ and attains it at all lengths, including one. A change of sign in the negative path would give a different constant term and would fail this direct test.
\end{example}

\section{Approximating a convex conjugate by finite local data}\label{sec:adaptive}

We next design the rank form needed in Theorem~\ref{th:transfer}. Suppose an infinite branch selects a slope $x$, a value $D(x)$ and a vector $u\in P_x$. We want the linear objective to read $s x-D(x)$ while a finite penalty enforces consistency of this description. A uniform mesh of width $h$ gives an $O(h)$ error for a Lipschitz function. If every interval incurs an error of that order, summing the losses across the mesh need not give a small bound. We therefore adapt the mesh to variation of the slope. The estimate on the \emph{number} of intervals will matter as much as the approximation error.

\subsection{Effective evaluation}

Extend $D$ outside $[0,1]$ affinely with slopes zero on the left and one on the right. It is convex, nondecreasing and 1-Lipschitz. It can be evaluated with the same polynomial-time convention. Indeed on a dyadic mesh of size $2^{-n-4}$ in $s$, maximize the concave function $sx-f(s)$ by interval trisection with approximate comparisons. Here are details avoiding exact equality tests. With more than twelve mesh steps left, choose the two interior mesh points closest to the trisection points. If their values differ by more than twice the evaluation tolerance, as measured by the approximations, drop the outer part on the lower side. Otherwise keep the middle interval. By monotonicity of secant slopes the lost maximum in the latter case is at most eight times the tolerance, since either discarded interval has length at most twice the middle length. There are $O(n+1)$ rounds and the remaining mesh values can be compared directly to the same tolerance. Using tolerance $2^{-n-10}/(n+1)^2$ suffices, with mesh error bounded by Lipschitz continuity. This is a complexity estimate only.

More explicitly, in an approximate tie the true values at the two internal points differ by at most four tolerances. Extrapolation by the secant line on either side bounds a missed maximum by this difference times the ratio of lengths. In the strict case the discarded outer part cannot improve the value at the retained internal point. The mesh step is fixed throughout this search. All test points have length linear in $n+1$. For dyadic $x$ of length $l$ the products with these points require only $O(n+l+1)$ bits. An extra guard precision before final rounding gives the stated dyadic evaluation convention.

\subsection{Adaptive intervals}

Fix $q=2^{k+4}$ and $R=q^2$. At level $n$ let $\epsilon_n=R^{-n}$. A node is a dyadic interval $J=[a,a+h]$. Put
\[
 \nu(J)=\frac{D(a+2h)-D(a+h)}h-\frac{D(a)-D(a-h)}h.
\]
The two exterior slopes bracket all secants on $J$. For a subinterval the exterior slope bounds can only narrow, by monotonicity in the two endpoints. Thus $\nu$ decreases under passage to subintervals. We maintain
\[
                  h\le q^{-n},\qquad h\nu(J)\le 3\epsilon_n .                \tag{D2}
\]
The root is $[0,1]$. First split a parent into $q$ equal pieces. On each new piece $J'$ estimate $|J'|\nu(J')$ to error at most $\epsilon_{n+1}/4$. Accept if the estimate is at most $2\epsilon_{n+1}$, otherwise bisect and repeat on the halves. This ends by the time the relative length reaches $1/(2R)$, by (D2) for the parent. Thus only finitely many possible subdivision patterns occur. Ties in all approximate decisions are resolved in a fixed deterministic manner. The next level satisfies (D2).

To count intervals, note that among aligned dyadic intervals of any fixed length $h$, the sum of $\nu$ is at most two, by telescoping the exterior slopes. Thus the number of additional bisections of intervals of that size in forming level $n+1$ is at most $2h/\epsilon_{n+1}$. Sum over dyadic $h\le q^{-n-1}$. This gives the recurrence $N_{n+1}\le q N_n+4q^{n+1}$, which by itself has a factor $n+1$. We use the resulting bound
\[
                            N_n\le (1+4n)q^n.                                 \tag{D3}
\]

For the monotonicity claim, if $[a',a'+h']\subset[a,a+h]$, then both endpoints of $[a'-h',a']$ are to the right, weakly, of those of $[a-h,a]$. The opposite order holds for the right exterior intervals. For the count, write $p_j$ for the secant slope on $[jh,(j+1)h]$. Then $\nu=p_{j+1}-p_{j-1}$, so summing over all cells of a given dyadic mesh leaves at most two differences, each at most one. Every additional bisection requires $h\nu>\epsilon_{n+1}$, since the tolerance is $\epsilon_{n+1}/4$. The estimate (D3) follows by summing a geometric series of cell lengths and then iterating the resulting recurrence.

\subsection{A finite collection of affine corrections}

At each node choose a multiple $v$ of $\epsilon_n$ approximating $D(a)$ to within $\epsilon_n$, and a multiple $d$ of $\epsilon_n/h$ approximating the chord slope on $J$ to within $\epsilon_n/h$. These are obtained by deterministic approximation and rounding. Then
\[
             |D(x)-v-d(x-a)|\le 5\epsilon_n \quad(x\in J).
\]
For each child, with primes denoting child data, put
\[
 \alpha=(a'-a)/h,\qquad \beta=h'/h,\quad
 U=(v'-v-d(a'-a))/\epsilon_n,\quad V=(d'-d)h'/\epsilon_n.
\]
All these numbers lie in a \textbf{fixed finite rational set}. Indeed $\alpha,\beta$ range over a finite dyadic set. The last two numbers have denominators bounded by the same subdivision denominators and $R$, and absolute values bounded by six by the preceding chord estimates and (D2). The tuple of subdivisions and coefficients at a node is its type. Given the finite sequence of child indices it is determined in polynomial time in the depth, by evaluating only the subdivisions along that path. All arithmetic lengths are linear in depth apart from polynomial working precision. Invalid child indices are detectable in the same bound.

In detail, the difference between the chord and the function at an interior point is at most $h\nu(J)$. Rounding the two coefficients then adds at most $2\epsilon_n$. For $U$ one uses this estimate at the child left endpoint and adds $\epsilon_{n+1}$. For $V$ both exact chord slopes lie between the exterior slopes of $J$, and hence
\[
                 |V|\le3\beta+\beta+1/R.
\]
The dyadic quantities $\alpha,\beta$ have denominators at most $2R$, while $v/\epsilon_n$ and $dh/\epsilon_n$ are integers. Thus all admissible coefficients belong to an explicitly enumerable finite grid. It is enough to use a superset of the actual types. A type records the ordered subdivision together with the correction data for every child, including its position and relative length.

To determine a type at depth $n$, one recalculates the choices at each ancestor from its endpoints. The number of cells examined per step is bounded by a constant depending on $q$. The mesh depths are at most $n\log_2(2R)$, and the value precision needed is at most $(n+1)\log_2 R+O(1)$ bits. This last bound follows because $h\nu$ is a signed sum of four function values and because $dh$ approximates a difference of two function values. Division by very small $h$ causes no demand for extra function precision.

\begin{example}[Smooth and nonsmooth conjugates]
For $f(s)=s^2/2$ the conjugate is $x^2/2$ and the exterior slope variation away from the two ends is $2h$. Thus the product used for refinement is proportional to $h^2$. For $f(s)=a s$ with $0<a<1$ the conjugate is $(x-a)_+$. Cells near $a$ may have variation of order one. The refinement permits lengths of order $\epsilon_n$ there, even though the overall count in (D3) is of order at most $(n+1)\epsilon_n^{-1/2}$. No test of whether a particular cell contains the exact break point is needed.
\end{example}

\subsection{Local equations for a distribution of addresses}

At each subdivision append $k$ binary digits $z$, one per payload coordinate, in addition to the child index. An infinite branch decodes to a point $(x,u)$ by interval intersection and binary expansion. All expansions are admitted. A branch must lie over $P$. The invalid prefixes from this last requirement are enumerable, by testing containment of closed decoding boxes in listed open exclusions. Every point of the complement has such a prefix.

At a word $w$ use nonnegative mass $M$, a local abscissa $0\le X\le M$, a signed ordinate $|Y|\le 8M$, and a payload $0\le Z\le M$ coordinatewise. With subscripts $c$ ranging over children including their digits require
\[
 \begin{aligned}
 M &= 2\sum_c M_c,\\
 X &= 2\sum_c(\alpha_c M_c+\beta_c X_c),\\
 Y &= 2\sum_c(U_c M_c+V_c X_c+Y_c/R),\\
 Z &= \sum_c(z_c M_c+Z_c).
 \end{aligned}                                                              \tag{D4}
\]
Here a child has normalized coordinates $(x-a')/h'$ and $(D(x)-v'-d'(x-a'))/\epsilon_{n+1}$. These explain (D4) by affine substitution. For $Y$ one can store $Y+8M$ instead, with a $16M$ cap. In particular the equations always have bounded rational coefficients.

The child variable $X_c$ is in the coordinates of its own interval. For a point in that child with local coordinate $\xi$, the parent abscissa is $\alpha_c+\beta_c\xi$. The corresponding parent ordinate is
\[
 U_c+V_c\xi+
 \frac1R\,\frac{D(x)-v_c-d_c(x-a_c)}{\epsilon_{n+1}}.
\]
This explains why the ordinate balance is linear even though $D$ need not be differentiable. The factor of two in the mass, abscissa and ordinate equations keeps the total multiplicity of a single branch summable. Each payload coordinate shifts by one binary digit, which cancels that factor in its own balance.

\section{Implementation by linear ranks}\label{sec:tape}

\subsection{The finite instruction theorem used here}

We give the precise input from Chen \cite[Section 2, Lemmas 2 and A]{Chen}. The rank of a tuple is the dimension of the sum of the corresponding subspaces. For the rest of the rank construction write
\[
 H(U\mid V)=H(U,V)-H(V),\qquad
 I(U;V)=H(U)+H(V)-H(U,V).
\]
These rank quantities are nonnegative, as is the total correlation $\sum_i H(B_i)-H(B_1,\ldots,B_l)$. All are integer linear forms in the full rank vector. The template takes a \emph{finite} alphabet, control set and instruction list. Stack contents have a bottom symbol, never written. A one-sided configuration at word $w$ uses the reversal of $w$ on its right stack and head position $-|w|$. Thus the most recently appended letter is on top. A two-sided configuration has a head position and one stack to each side. A digit at depth $j$ lies $j$ sites from the head on its side, with depth zero at the head. The bottom contributes to occupied length.

The following are the parts of the theorem that will be used.
\begin{enumerate}
\item A stationary instruction on the right stack compares the sum of $a$ source potentials with the sum of $b'$ target potentials at the same word, with $a,b'\ge1$ and $a+b'\le3$. Repeated controls are allowed. One-sided instructions can push a specified letter or pop a specified nonbottom top, with one source and one target.
\item A two-sided step moves the head one site, pops the stack in the direction of motion if nonempty, and pushes the written symbol on the other stack. The scanned symbol can be kept in the finite control. Each step admits two copies of the same source and one target, or one source and two copies of the same target. A terminal test compares one source to zero. Guards specify all active source tops. We include separate guards when an operation should apply for every top.
\item There is an effectively constructed finite rank list with six frame subspaces, of total individual rank $F$, and a nonnegative integer linear defect $\Delta$ given by a sum of conditional ranks and mutual informations. Given an arrangement and a finite interval of tape positions, there are simultaneous potentials in $[0,F]$ at all configurations in it. For each applicable instruction with occupied union length $l$ they satisfy
\begin{equation}\label{eq:instruct}
  \sum_{\rm source}\varphi
       \le\sum_{\rm target}\varphi+4096\,l\Delta .
\end{equation}
For a terminal test, $l$ uses just the source. A one-sided entry potential is at most its two-sided counterpart with empty left stack plus $3\Delta$.
\item The empty-word value of a one-sided control at site zero is an integer linear rank form. With the three site-zero frames $B_j$ it is $\sum_{j=1}^3 H(B_j\mid E_j)$ where $E_j$ is the tuple of state and right-bottom readouts for column $j$. In the exact finite models these readouts are coordinate projections inside the respective frames.
\item For a finite multiset of labeled roots, each carrying a control and stacks, one may separately for each instruction inject all matching source slots into the prescribed target slots, respecting the stack update. Within one rule slots of repeated controls count separately. Across distinct rules the same root may be used again. Entry roots have empty left stacks. No root may match a terminal test. In a nonterminal rule $\rho$ one may omit $b_\rho$ source slots. The resulting finite binary arrangement has
\[
 \Delta\le 6\sum_\rho b_\rho,\qquad
 F=6\sum_{\rm roots}(1+\text{number of positive-depth digits}).
\]
Each empty-word one-sided readout gives three times its empty-word root count. Positive-depth digits include bottom when it has positive depth. The construction of \cite[Section 2.4]{Chen} uses the direct sum of the six coordinate frames, so the other template variables lie in their span.
\end{enumerate}

The finite-interval and finite-model assertions have different uses. The former supplies inequalities for every arrangement without restricting its dimensions. The latter produces examples from prescribed root counts. We do not infer the existence of an arrangement from arbitrary assignments of potentials.

We use several entry controls. To check this minor extension, give each entry the left-bottom readout charge of \cite[Section 2.1]{Chen} in each column and at both parities. The forward inequality for each entry then follows individually with the same total defect, and these charges vanish on the coordinate model because the corresponding left stacks are empty. All other charges in the finite template are already indexed by the individual rules or are common to all controls.

\subsection{Compiling a local balance}

An equality $A+B=C$ uses the two comparisons in opposite directions, implemented separately for each possible top. For example the forward comparison has one source slot each at $A,B$ and one target slot at $C$. In the reverse comparison the two positions are targets. Larger integer coefficients use repeated leaves in a finite binary tree, and negative terms go on the other side. A nonnegative slack implements a cap. A comparison against zero can instead use $2A\le A$ if one wishes to allow a boundary error in a finite lift. For local equations with child data one first puts a copy at the parent of the child's total register. One comparison pushes the child's letter from the copy control, and the other pops that letter from the child control. A constant number of operations, depending only on the finite table, gives an error bounded by a constant times $(n+2)\Delta$ at depth $n$ before any tests of types.

We implement $Y$ as $\widetilde Y=Y+8M$ throughout. A nonnegative slack enforces the cap $\widetilde Y\le16M$. All arithmetic comparisons use the shifted variable with the corresponding $M$ terms moved explicitly. Only signed linear forms, never negative potentials, are used for $Y$ in estimates.

\subsection{Checking coefficients with two-sided instructions}

\textbf{Type checks.} At each word split each nonnegative stored potential, including the shifted ordinate, into a sum of components indexed by possible types, with componentwise caps against the corresponding mass. Use a larger fixed alphabet if necessary to cover all valid child indices. Require zero mass for invalid words. For each proposed type use its mass component as an entry control for a deterministic test. After a fresh first step, with the entry control never visited again, it ends without an outgoing rule on agreement, and with a terminal zero test on disagreement or an invalid word, regardless of proposed type. Each such execution starts with empty left stack, as in \cite{Chen}. Multiple fresh entry controls simply require their respective bottom tests, with disjoint machine controls. On the one-sided stacks use only the intended finite word alphabet for branching. If additional tape symbols are needed, unused top guards may be given zero readings.

The quantitative detail here is essential. Use machine steps alternating one source to two identical target slots and two identical sources to one target slot. This is allowed by \cite[Section 2]{Chen} by tagging the control with parity. The product of the successive destination to source ratios through any initial segment is one or two. Thus an incorrect component is bounded by $p(n)\Delta$ for a fixed effective polynomial $p$ at depth $n$, by summing the local errors through the polynomial-time check, including the one-sided to two-sided entry error $3\Delta$. In the converse lift carry the initial multiplicity at even steps and half at odd steps, clearing denominators. Separate copies for distinct visits give the needed injections. The sum of frame positions used by the check per unit of initial multiplicity is polynomial in $n$. This balance permits deep coefficient queries without exponential losses.

\textbf{Arithmetic.} Use a full finite alphabet of possible child labels with digits. Equations comparing the parent with its children must use the type of the \emph{parent} for the coefficients. More explicitly copy each child's total registers to the parent by one-sided push and reverse pop, using separate copy controls. Split these copies there by the parent type as well, with the corresponding copied mass as cap base. Check the copied mass components by separate executions of the same parent test. Set disallowed child copies to zero in that type. Impose (D4) on each type with its own split copies. This avoids any products of unknown potentials. Rational coefficients are cleared, negative terms moved across, sums implemented by stationary binary additions and equality by both comparisons, with nonnegative slacks for caps. Use terminal tests or the inequality $2V\le V$ for a zero condition.

Finally run a separate machine from the total mass with a terminal test on detecting an enumerated forbidden prefix. Here use one source to two targets throughout. At zero defect a halt forces zero by propagation over its finite path. In finite lifts a run of length $l$ costs at most the terminal generation in omitted slots when it has not halted.

Here is a more explicit bound for the step propagation. Along a two-sided run of $J$ steps write $a_i$ for the current potential and $r_i$ for the ratio of target to source multiplicity. The comparisons with the source multiplicity divided out are
\[
 a_i\le r_i a_{i+1}+4096(n+2J+4)\Delta .
\]
At step $i$ the occupied length is at most $n+2J+4$ since the total stack length grows by at most one per step. Starting with $r_0=2$ and alternating with $1/2$ gives
\[
 a_0\le 2a_J+8192J(n+2J+4)\Delta.
\]
This estimate includes the case of a terminal test by bounding $a_J$ with~\eqref{eq:instruct}. With the additional entry charge, a rejecting run therefore bounds the initial one-sided mass by an explicit constant times $(n+J+4)^2\Delta$. A successful check stops at an unconstrained final state. The corresponding transition has no further outgoing step and no terminal test. This will permit exact finite lifts of all accepting runs.

Use distinct programs for the proposed parent types, with a separate entry for each mass being checked. A program reconstructs the interval from the right stack, verifies validity of the word and compares the proposed type with the deterministic one. The number of different entry states is finite even for the split copies, since the set of possible child indices is finite. To avoid any unintended use of inactive tape symbols one may test for membership in the word alphabet in these programs. A one-sided arithmetic control containing an invalid letter deeper in its stack then has all its mass components rejected. A check of the enumerated forbidden prefixes can first read and store the entire word, then simulate the enumeration and the containment tests. Invalid words need no nonzero roots in a finite model.

\subsection{Consequences for arbitrary arrangements}

Consequently at every valid node (D4) and the caps hold with additive errors at most $p_1(n)\Delta$ for one effective polynomial $p_1$. Indeed only boundedly many additions and comparisons occur per node, and each incorrect summand is controlled by the type test and caps. One may enlarge the tape window for each desired finite collection of nodes and paths. This gives simultaneous estimates at every prescribed finite depth. At zero defect on the closed rank cone the exact equations at all words, with zero mass at forbidden prefixes, follow by diagonal compactness of bounded potentials on increasingly large finite windows of approximating arrangements. For conic combinations sum the potentials with the same coefficients.

When the root mass $M_0$ is positive these equations give branch probabilities $2^{|w|}M_w/M_0$ on cylinders. The measure is supported over $P$. At the root,
\[
        X_0/M_0=\mathbb E x,\qquad Z_0/M_0=\mathbb E u,\qquad
        (v_0 M_0+d_0 X_0+Y_0)/M_0=\mathbb E D(x).                           \tag{D5}
\]
Indeed repeated substitution gives conditional abscissae within the corresponding intervals and conditional ordinates within $13\epsilon_n$ of the conjugate at those abscissae. The remaining payload uncertainty is at most $2^{-n}$. The subscripts here indicate the empty word, with $Z_0$ in (D5) a vector of potentials.

More precisely, for a spatial interval at depth $n$ with positive cylinder mass, the conditional mean abscissa inferred from the registers lies in $[a,a+h]$. The inferred conditional mean ordinate is $v+dhX/M+\epsilon_n Y/M$, within $13\epsilon_n$ of $D$ at that abscissa. On the entire cylinder $D$ varies by at most $h$. Substituting the local equations in the root forms to depth $n$ therefore gives errors at most $q^{-n}$ for the abscissa, $13\epsilon_n+q^{-n}$ for the ordinate, and $2^{-n}$ for each payload coordinate. Cylinder consistency and the usual extension theorem for probability measures \cite{Billingsley} give~(D5) by taking limits.

At a fixed finite depth, to derive the equations up to the stated errors one needs only all child copies, the finite arithmetic trees, and finitely many terminating type computations. The time bound for each such computation is known before choosing a window. Truncating the separate exclusion test does not alter these estimates. To obtain the support assertion at zero defect one includes increasingly many steps of every such exclusion test and then takes a diagonal limit. On a forbidden branch some finite prefix is rejected, so that one of its cylinders has zero probability. There are only countably many finite prefixes.

\section{A uniform support bound away from the exact equations}\label{sec:penalty}

All potentials in this section are first evaluated on finite arrangements. We need a bound which depends on the defect, rather than a qualitative statement at defect zero. If we only knew that the prescribed balances held on a face, leaving that face by a tiny amount could yield a much larger gain in the objective. Our bound rules this out uniformly in $s$.

\subsection{The stopping rule}

For fixed $s$ put $g(x)=D(x)-sx+f(s)$. This is nonnegative, convex and 1-Lipschitz. At a node define
\[
 B_w=v-sa+f(s),\qquad C_w=(d-s)h,\qquad
 G_w=B_w M+C_w X+\epsilon_n Y .
\]
Equation (D4) gives
\[
        |G_w-2\sum_c G_c|\le
          p_1(n)(|B_w|+|C_w|+\epsilon_n)\Delta.                              \tag{D6}
\]
Stop on an interval if $\min(B_w,B_w+C_w)\ge 8\epsilon_n$. By the caps this gives
\[
                G_w\ge -p_2(n)(|C_w|+\epsilon_n)\Delta
\]
for a fixed polynomial $p_2$, since total mass is genuinely nonnegative. On every continuing interval one endpoint has $g\le13\epsilon_n$, by the chord estimate. In particular
\[
 |B_w|+|C_w|+\epsilon_n\le 20\epsilon_n+2\operatorname{osc}_J g ,
\]
using $|B_w-g(a)|\le\epsilon_n$ and $|C_w|\le\operatorname{osc}_J g+\epsilon_n$.

The $Y$ term may be signed, so it is worth checking the endpoint argument. In the exact system, $0\le X\le M$ and $Y\ge-8M$ imply
\[
 G_w\ge\big(\min(B_w,B_w+C_w)-8\epsilon_n\big)M.
\]
For estimates with errors, $X$ can be clipped to $[0,M]$ at cost at most a polynomial times $\Delta$ in the variable, and the lower cap on $Y$ can likewise be enforced. The loss in $G_w$ carries a factor $|C_w|$ or $\epsilon_n$, respectively. No cap error has to be multiplied by $|B_w|$ at a stopped node. For a continuing interval one endpoint satisfies the strict reverse stopping test, and the chord approximation differs from $g$ there by at most $5\epsilon_n$. This proves the asserted localization.

\subsection{Variation over the continuing intervals}

At level $n$, the spatial intervals before payload duplication have disjoint interiors. Every continuing one lies in $\{g\le13\epsilon_n+q^{-n}\}$. This sublevel is an interval and the variation of $g$ there is at most $2(13\epsilon_n+q^{-n})$, by convexity. Thus by (D3) the sum of coefficient norms $|B_w|+|C_w|+\epsilon_n$ over continuing nodes, including all payload choices, is at most
\[
                           C(n+1)2^{kn}q^{-n}.                              \tag{D7}
\]
Each immediately stopped child has $|C_c|+\epsilon_{n+1}\le\operatorname{osc}_J g+2\epsilon_n$ in terms of its parent. Hence the total stopped-child costs at that generation are controlled by the same bound times a fixed branching constant and $p_2(n+1)\Delta$.

For the variation estimate, write $J_1,\ldots,J_e$ for the spatial intervals still active before digit choices in the other $k$ coordinates. Their total oscillation is bounded by the variation on the containing sublevel interval, since their interiors are disjoint. That variation is at most twice the height of the sublevel interval, by monotonicity on either side of any minimum. Thus the spatial sum is bounded by
\[
 20(1+4n)q^n\epsilon_n+4(13\epsilon_n+q^{-n}).
\]
The bound counts the $2^{kn}$ payload multiplicities only after taking this sum. It remains valid in the presence of flat portions, where very many intervals may continue. For the child estimates one uses $\operatorname{osc}_{J_c}g\le \operatorname{osc}_J g$ and $|C_c|\le\operatorname{osc}_{J_c}g+\epsilon_{n+1}$.

\subsection{Summing the local errors}

Apply (D6) at continuing nodes with incoming weights $2^n$. All errors sum to at most $C_0\Delta$ with an effective integer $C_0$, since $2^{k+1}/q<1$. Include any initial stopping cost by increasing $C_0$. The continuing remainder tends to zero by (D7) and the potential bound by a fixed multiple of $F$. These estimates are uniform over the finite windows used to justify each cutoff. We obtain on the entire closed rank cone
\[
                 (v_0 M_0+d_0 X_0+Y_0)-s X_0+f(s) M_0
                       \ge -C_0\Delta .                                     \tag{D8}
\]

Here $M_0,X_0,Y_0$ denote the empty-word registers and $v_0,d_0$ the data of the root interval. In taking the limit the potentials at deeper nodes may be different in different windows. This causes no passage-to-the-limit assumption about the local errors. At any cutoff $N$ the same fixed root form is bounded below by the negative of the accumulated errors and a remainder bounded by a constant times
\[
                 (N+1)F(2^{k+1}/q)^N.
\]
Indeed $|Y|\le9F$ even without the cap since $Y=\widetilde Y-8M$. Increasing the window kills this remainder for a fixed arrangement. The accumulated errors use the same effective series for every arrangement. The resulting inequality is a closed homogeneous linear inequality for each fixed $s$, and therefore extends to the closed conic hull.

\section{Lifts and normalization}\label{sec:normalize}

\subsection{Finite realizations of a branch}

For a branch over $P$, keep just its first $l$ levels with mass $2^{-n}$ at depth $n$. Use the left endpoint $x_l$ and rounded value $v_l$ at the final interval, and the truncated payload. At each retained node take $X/M=(x_l-a)/h$, $Y/M=(v_l-v-d(x_l-a))/\epsilon_n$ and $Z/M$ equal to the remaining payload suffix. These satisfy the caps because $|v_l-D(x_l)|\le\epsilon_l$. They obey (D4) before depth $l$. At depth $l$ the only nonzero parent coordinate among $M,X,Y,Z$ is $M$. All checks use true types and the forbidden-prefix machines do not halt.

Here are details on the boundary of the finite lift. Use separate arithmetic controls for intermediate sums, evaluate both sides of every comparison at the chosen data, and allow unmatched slots in the final comparisons of (D4) at depth $l$. This includes any occurrences of $M$ introduced by storing the signed variable with its offset. The number of unmatched slots is bounded by a fixed multiple of $2^{-l}$ in units of the initial mass. Set all copies from missing children to zero. Every child copy on a retained edge matches both ways. Each inverse pop is guarded by the last letter, so the target within that rule is unique for a given prefix. On each true type the split copies and tests match, with zero data on other types. Include $l$ steps of each forbidden-prefix computation, assigning $2^{-n-j}$ multiplicity at step $j$. The total omitted source mass at their ends is at most $\sum_{n=0}^l2^{-n-l}$. There are no active terminal violations.

After common multiplication by an integer clearing all denominators, \cite[Lemma A]{Chen} now gives binary arrangements with $\Delta/M_0=O(2^{-l})$. In ratio to $M_0$ the frame sum is bounded by an effective integer independent of the branch and $l$. Indeed the arithmetic and type checks cost at most a polynomial in $n$ times $2^{-n}$ in positions at each retained level. The forbidden-prefix terms cost a fixed multiple of $\sum_{n,j\ge0}(n+j+2)2^{-n-j}$. Every series here has an effective bound. At the root the linear form $D_0'=v_0 M_0+d_0 X_0+Y_0$ tends after division by $M_0$ to $D(x)$, and the abscissa and payload converge as well.

We spell out why the counting of slots gives the required injections. After common scaling all assigned values are nonnegative integers in the shifted coordinates. For stationary rules one matches independently at each right word. Source and target sets in different words are disjoint. In a push, a target word within one rule has at most one predecessor word. The same is true for a pop because the letter popped is specified by the rule. Source copies of repeated controls count separately. Machine roots can be labeled also by execution and time for purposes of matching. At each step the roots of the next generation for this execution supply all the required target slots. Even if labels consisting of control and stacks coincide, roots of different visits are distinct. Each non-entry machine state in a run matches just its deterministic step for the given top symbols, or an accepting state with no outgoing rule. The one-sided arithmetic controls are separate from these non-entry states. Entry controls also have the stationary arithmetic obligations, for which one can reuse the root in a different rule. The finite lifts thus obey every applicable guard, including those at the last retained depth except for the counted omissions. In particular there are no omitted slots at terminal zero tests.

When a branch exists the frame bound divided by $M_0$ is effectively bounded without using an algorithm to find that branch. If the relation has no admissible branch, the same numerical bound can still be used, since it was derived solely from the coefficient bounds, the control table and the time bound for the terminating checks. This feature is needed when an empty relation is allowed.

\subsection{Turning potentials into ranks of single variables}

The root coefficients $v_0,d_0$ are integers. Apply the following normalization to the empty-word mass, abscissa and payload controls. Explicitly, for each of these potentials introduce a singleton $V$ complementing its evidence $E$ in the three site-zero frames $B$. Charge the nonnegative costs
\[
               H(V\mid B),\qquad I(V;E),\qquad H(B\mid V,E),
\]
where $H$ is rank, conditional rank is a rank difference and $I$ is intersection dimension. Charge frame total correlation and the conditional ranks placing the evidence components in the corresponding frames. With zero costs, frame independence makes $H(V)$ equal to the sum of the three conditional ranks defining the potential. The empty-word controls use one-sided evidence, as in Section~\ref{sec:tape}. Distinguish their singleton variables as $V_M,V_X,V_{Z,i}$.

Choose an integer $b$ above the bound on frame sum in units of $M_0$. Pad $V_M$ to $b$ independent equal-sized blocks, require all variables determined by those blocks, and enforce equality of sizes by auxiliary spaces making each other block and $V_M$ part of a triple in which every pair is independent and determines the third. Include the corresponding total correlation, conditional rank and intersection costs. Write $\Gamma$ for the sum of all costs including $\Delta$, and $\tau$ for total rank. Then
\[
             |\tau-bM_0|+|H(V_X)-X_0|\le C_1\Gamma .
\]
Indeed the zero-cost identities follow by the chain rule and submodularity even on normalized monotone submodular functions. The bound follows by maximizing ratios at the positive-cost vertices of their rational polytope on $\tau=1$ and using convexity. For the finite lifts the evidence consists of coordinate spaces. Choose complementary coordinates and then pad to total dimension $bM_0$, using diagonal spaces for the triples. All added costs vanish.

Here $E$ in the three displayed costs is the joint tuple $(E_1,E_2,E_3)$ for the given register, and $B$ is the corresponding joint frame tuple. At zero cost $H(B)=H(E)+H(V)$ by the containment, independence and spanning conditions. Furthermore,
\[
 H(B)=\sum_j H(B_j),\qquad H(E)=\sum_j H(E_j).
\]
The latter follows since adjoining $E_j$ to $B_j$ does not change either individual or joint ranks and restriction cannot increase total correlation. Hence $H(V)=\sum_j H(B_j\mid E_j)$, as required. A triple of pairwise independent variables in which every two determine the third has each two-term sum of ranks equal to the joint rank, so the three individual ranks agree. These deductions use only monotonicity and submodularity. In particular, no representability test is needed in the finite rational computation of $C_1$.

In the coordinate lifts, for each converted potential one can use the subspace of the three frames on the complementary coordinates to $E$. These choices need not be independent of one another. To pad, enlarge the ambient space to dimension $bM_0$ and complete $V_M$ to a direct sum of $b$ blocks. The graph of any isomorphism from $V_M$ to a second block provides the required auxiliary member of a triple. The original frame variables and their readouts do not change. Thus all additional costs vanish simultaneously. The total rank of the extended arrangement equals the dimension of the enlarged ambient space.

\subsection{A single penalty and the proof of the main theorems}

With $N>C_0+2C_1$ an integer take
\[
                  L=-D_0'-N\Gamma .
\]
By (D8),
\[
       f(s)\tau/b-L-sH(V_X)\ge (N-C_0-2C_1)\Gamma .
\]
On $\tau=1$ equality forces zero costs, hence $M_0=1/b$. By (D5) equality then requires $\mathbb E g(x)=0$, precisely support on $I_s$. The projected coordinates after multiplication by $b$ therefore lie in the right side of~\eqref{eq:proj}, by compactness. Every indicated point lifts by the finite approximations and passage to the closed rank base. Convex combinations lift by convexity of that base.

For clarity, the lower bound consists of (D8) plus $N\Gamma$ and the terms
\[
 f(s)(\tau-bM_0)/b-s\big(H(V_X)-X_0\big).
\]
The forms $M_0,X_0,Y_0$ are integer linear because $Y_0$ is the difference of the shifted form and $8M_0$. Thus $L$ is indeed integer linear. We can and do choose $N$ so that
\begin{equation}\label{eq:gap}
 f(s)\tau/b-L-sH(V_X)\ \ge\ \Gamma.
\end{equation}

Apply Theorem~\ref{th:transfer} to $L$ with $X$ there the label of the singleton $V_X$. Read $Z_0$ at the designated copy of $V_X$, and $Z_i$ at that of $V_{Z,i}$ for the corresponding payload. In any of the four limiting regions the score of a maximizing rate vector is given by the same rank optimum. Hence~\eqref{eq:gap} gives~\eqref{eq:upper}. At equality every limiting optimizer has the indicated designated rates of a rank point of zero cost. Its representation~(D5) and the vanishing expectation of $g$ imply~\eqref{eq:proj} in the forward direction. The set under the convex hull is compact, so the expectation of the address and payload lies in its convex hull by finite-dimensional convexity.

Conversely, given an address in $I_s$ and a point of its section, select a nested interval sequence through the address and any binary expansions of the other coordinates. The finite lifts after normalization have a subsequence converging to a zero-cost point with the prescribed coordinates. Their root values give equality in~\eqref{eq:gap} with zero on both sides. If $P$ has an empty section at some other address this causes no difficulty. The linear lifts of Theorem~\ref{th:transfer} give the required rates. Time sharing realizes their convex combinations. When the right side of~\eqref{eq:proj} is empty, the forward implication excludes contact. These arguments prove Theorem~\ref{th:faces}, including the contact assertion. Equation~\eqref{eq:balance} bounds every finite-length objective by $m$ times the actual limiting optimum plus $Kt$. This also covers the case of no contact. Theorem~\ref{th:main} follows as stated.

\section{Evaluation with a larger time budget}\label{sec:exp}

The construction has some freedom in how the computational costs are distributed down the tree. We give an extension to specify how much of the polynomial-time hypothesis was used. All time bounds below count elementary steps on a deterministic Turing machine with dyadic numerators and denominators written in ordinary binary and precision requested in unary.

\begin{theorem}\label{th:exp}
Theorems~\ref{th:main} and~\ref{th:faces} also hold when evaluation at a dyadic argument of description length $l$ to error $2^{-m}$ has a supplied time bound
\[
                     P(l+m+1)\,2^{m/64}
\]
for a fixed polynomial $P$. One may use a deterministic machine with a fixed finite number of tapes.
\end{theorem}

\begin{proof}
Choose $q=2^{8(k+2)}$, $R=q^2$ and $a=q^{1/2}$. In this proof write $a_J$ for a left endpoint to distinguish it from the multiplicity $a$. Keep the subdivision and local coordinates, but replace the common factor two in the first three balances of (D4) by $a$. Replace the fourth balance by
\[
                 Z=\frac a2\sum_c(z_c M_c+Z_c).
\]
Use cylinder weights $a^{|w|}$ and branch masses $a^{-|w|}$. All equations remain finite integer instructions after clearing denominators. Substitution gives the same coordinate functions, since the additional factor in the fourth balance cancels the change of mass. The incoming weights of the support estimate now grow as $a^n$.

To bound the time of an individual type check at depth $n$, the required accuracy of $D$ is at most $(n+1)\log_2 R+O(1)$ bits, as in Section~\ref{sec:adaptive}. Trisection needs only $O(\log(n+2))$ extra bits of precision in calls to the evaluation procedure. All arguments have length $O(n+1)$, with constants depending on the fixed parameters. Thus an implementation on a fixed number of tapes takes at most a polynomial in $n+1$ times $q^{n/32}$. Approximate outputs can be truncated immediately with two guard bits. One can request a dyadic answer on a prescribed binary mesh, or convert a dyadic rational written as numerator and power-of-two denominator by scanning for the bit position of the leading digit and shifting by the specified exponent. This last operation can be performed in time linear up to logarithmic factors in the answer length on multiple tapes.

A one-tape simulation by scanning all active work on each step costs at most the square of the time up to a constant factor. It gives $J\le P_1(n+1)q^{n/16}$ steps in the two-sided check for an effective polynomial $P_1$. The accumulated error bound of Section~\ref{sec:tape} is thus at most
\[
                  P_2(n+1)q^{n/8}\Delta.
\]
The same factor without $\Delta$ bounds the frame cost per initial unit of checking mass. Indeed we retain at most $J+1$ generations and each uses at most $n+2J+4$ positions per root. The type computation is deterministic and always terminates in the stated bound.

The two sums which previously used polynomial estimates at depth $n$ are still convergent. In finite lifts the type-check costs are bounded by a polynomial times $(q^{1/8}/a)^n$. In the support estimate the sum over continuing spatial intervals is unchanged, yielding a polynomial times
\[
                   (a\,2^k q^{1/8}/q)^n .
\]
Both ratios are strictly less than one. The stopped-child costs obey the same bound with a constant factor. The separate semidecision tests retain their one-to-two execution rule, and their frame series is dominated by a constant times
$\sum_{n,j\ge0} a^{-n}2^{-j}(n+j+2)$. Cutting the arithmetic at depth $l$ loses only a constant times $a^{-l}$ initial units. The error from the other cutoffs tends to zero as before. These estimates are effective because all polynomial bounds and ratios are known. No change is required in the normalization or the channel construction.
\end{proof}

This extension is a sufficient evaluation bound. It is not a complexity classification of capacity functions. The execution rate of the separate test for membership in the complement of $P$ remains unrestricted.

\section{One quadratic curve with all compact convex optimal projections}\label{sec:quad}

We now keep the graph fixed as the target varies. In this section and the next we use $f(s)=s^2/2$. The entire slope variable is available since $I_s=\{s\}$, including the endpoints under our convention. The scale $c$ in the capacity equals $2b$.

\begin{theorem}\label{th:universal}
For each $k\ge1$ there is a graph of the type of Theorem~\ref{th:main}, with positive integers $A,b$ and capacity
\[
                     C(s)=A+s^2/(2b),
\]
for which every nonempty compact convex set in the $k$-cube occurs as
\[
 \{b(r_{Z_1},\ldots,r_{Z_k}):B_s(r)=C(s)\}.
\]
Each target occurs for some $s$ in every interval $(0,\epsilon)$ within the parameter range, simultaneously for all four models. For effectively closed targets $s$ can be chosen rationally and effectively from the complement enumeration and a positive rational tolerance.
\end{theorem}

\begin{proof}
We construct one effectively closed relation with all the required sections. The graph will then come from Theorem~\ref{th:faces}. A relation with all nonempty compact sections is sufficient, because the conclusion there automatically takes the convex hull in each section for this choice of $f$.

First make a uniform family of nonempty compact sets from *all* programs listing relative open rational boxes. Ignore malformed output. Begin with the cube and remove each listed box unless its removal would leave the current set empty. This finite test is decidable by the order of rational endpoints in each coordinate, including the endpoints themselves. The remaining sets are nested nonempty compact sets and have nonempty intersection. If the original complement description gives a nonempty set, no box is skipped. Thus we have uniformly effectively closed sets $K_e$, always nonempty, including every nonempty effectively closed set under its own description.

There is also a closed relation over binary streams with all nonempty compact sets as sections. Let the bits select which rational boxes from a fixed enumeration to remove, using the same rule. Each removal is decided by a finite prefix, so the relation is effectively closed. A stream selecting precisely all boxes disjoint from a desired nonempty compact set gives that set.

At level $j\ge1$ reserve a disjoint closed rational interval
$[2^{-j},3\cdot2^{-j-1}]$. In its left third place $j$ distinct interior rational points carrying $K_0,\ldots,K_{j-1}$. In the right third place an affine middle-thirds Cantor set carrying the stream relation by ternary digits zero and two in the rescaled interval. These prescriptions are effectively closed over the reserved addresses. For example one can enumerate the relative exclusions in the Cantor part using the separated intervals for finite prefixes.

To supply nonempty sections at \textbf{all other parameters} without affecting the assigned ones, one must respect closedness at the reserved addresses. Here is a construction avoiding any requirement of a computable choice from a section. Use the entire parameter to select boxes, via open conditions on $s$, and guarantee that the selected boxes never cover the cube.

More precisely, for each stage $n$ take a finite clopen partition of the reserved addresses in this level into individual rational points and Cantor cylinders of length $n$. On each part record the first $n$ stages of accepted removals, using bounded simulation for the rational programs and one bit per stage on the Cantor part. Enlarge the parts to pairwise disjoint open rational intervals inside the level interval, with each child closure inside its parent's open interval. This is possible effectively by the strict gaps between same-level cylinders and the room at the outer endpoints. Over such an open interval exclude the recorded boxes in the payload cube. At any given $s$ all applicable exclusions belong to one nested chain, hence leave a nonempty compact section by construction. At the prescribed addresses exactly the desired exclusions apply. Elsewhere the rules also define a closed relation, since the complement is an enumerated union of open rectangles. In particular the section at zero is the full cube.

For the applications below it is convenient to name the convexified relation explicitly.

Take the convex hull of each section. The resulting relation $P$ is effectively closed. By Carath\'eodory's theorem, membership has witnesses consisting of $k+1$ payloads from the original section and simplex weights with the prescribed barycenter. This is an effectively closed condition in a compact rational box, and projection preserves effective closedness here. Indeed one can enumerate closed rational boxes in the retained variables whose product with the entire witness box is covered by finitely many enumerated open exclusions, reporting their relative interiors. Compactness and closedness ensure these interiors cover the complement. Convex sections at the chosen addresses are unchanged. Equation~\eqref{eq:proj} applied to this $P$ proves the theorem.

\end{proof}

The convexification step also works for an arbitrary effectively closed relation on compact cubes, with the convex hull taken in each section. In the finite-cover argument one may use rational boxes enlarged slightly outside the unit cube. The simplex constraint and the barycenter identity have computably enumerable open complements, for example by evaluating the polynomial residuals with rational interval arithmetic. The finite cover test uses a grid of the rational endpoints, including lower-dimensional cells.

\subsection{A derivative in a second direction}

A real-valued function is upper semicomputable here if its strict sublevel sets at rational thresholds are uniformly effectively open. Use a different graph when the function changes in the next statement.

\begin{corollary}\label{cor:derivative}
Let $h_0:[0,1]\to[0,1]$ be upper semicomputable. There is a graph with the same quadratic form of capacity, with one payload user $Z$, in which
\[
 \left.\partial_{h+}\max_r\{B_s(r)+h r_Z\}\right|_{h=0}
                    =h_0(s)/b\qquad(0\le s\le1).
\]
This holds for each of the four rate regions.
\end{corollary}

\begin{proof}
Take $P_s=[0,h_0(s)]$ as the relation on slopes, where $f(s)=s^2/2$ as before. Its complement is the union over rational $a$ of the open conditions $h_0(s)<a<u$. Theorem~\ref{th:faces} identifies the largest $Z$ rate among maximizers. Each maximizing vector at zero supplies a lower bound on the positive difference quotient by its $Z$ rate. Maximizers at positive $h$ supply upper bounds by their own $Z$ rates, and every limit as $h$ decreases to zero is a maximizer at zero, by compactness. This gives the formula.
\end{proof}

On the single graph of Theorem~\ref{th:universal} with $k=1$, the analogous right derivative in the payload direction at rational bonuses already ranges, after scaling by $b$, over all upper semicomputable reals in the unit interval. For instance a right-enumerable real of halting degree is
\[
             1-\sum_{e\ \text{halts}} 2\cdot 4^{-e-1}
\]
with programs numbered from zero. The tail after each digit is strictly less than half its weight, so successive digits decide halting from approximations. The interval from zero to this real is effectively closed. The corresponding rational bonus can be chosen arbitrarily small. In fact on this one graph the following decision problem on \emph{all} rational $0<s<1$ is $\Pi^0_2$-complete, without a promise on where the rational came from. Does the derivative vanish? Equivalently, does every maximizing rate vector give rate zero to $Z$? For membership, require for every integer $n\ge1$ that the section miss $[1/n,1]$. Each miss is semidecidable by finite cover. For hardness, given an index of a partial computable function, list the boxes removing everything above $2^{-a_l}$ at stage $l$, where $a_l$ is the largest $a\le l$ for which the function has halted on inputs $0,\ldots,a-1$ by stage $l$. The remaining interval has maximum zero exactly for a total function. Use the rational parameter of Theorem~\ref{th:universal} for this interval. The reduction works inside every $(0,\epsilon)$ with fixed rational $\epsilon>0$.

These statements concern optimal rates and transverse derivatives. The one-parameter capacity in Theorem~\ref{th:universal} and Corollary~\ref{cor:derivative} is an explicit polynomial.

Here and below $\Pi^0_2$ and $\Sigma^0_2$ use a universal then existential quantifier or the reverse, over a computable predicate. Completeness uses computable many-one reductions. We use the standard completeness of totality for $\Pi^0_2$ and of halting for computably enumerable sets, as in \cite{Rogers,Soare}. For example, a predicate $\forall i\,\exists j\,R(e,i,j)$ reduces to totality by searching for the witness $j$ on input $i$. The coding of programs by integers can be any fixed acceptable enumeration.

\subsection{An exponential reliability threshold with rational input}

\begin{corollary}\label{cor:threshold}
On another fixed graph consider a rational $0<s<1$ and the target $A+s^2/(2b)$ for its weighted rate. The assertion that some $\delta>0$ makes every code meeting the target satisfy $\pi\le2^{-m\delta}$ is computably enumerable complete. This remains true within every rational neighborhood of zero.
\end{corollary}

\begin{proof}
Take an effective bijection between positive integers $n$ and pairs consisting of a program and a repetition index. Remove the open interval of radius $2^{-n}/5$ about $2^{-n}$ if the corresponding program halts, and denote the remaining subset of $[0,1]$ by $S$. These intervals are disjoint, and $S$ is effectively closed. Apply Theorem~\ref{th:faces} to $P=S\times\{0\}$ and $f(s)=s^2/2$. The upper curve is touched exactly on $S$.

If a parameter lies outside $S$ the gap above the true optimum is strictly positive. The estimate~\eqref{eq:sc} now gives the required exponent. At contact, linear codes converge to the target. If necessary enlarge the message alphabet of a unit-weight user by the least power-of-two factor that meets the target, sending a fixed symbol on extra messages. The previously successful tuples still succeed, so the loss in negative log success is at most the added message length, which is $o(m)$. No positive uniform exponent is possible. Thus the assertion is equivalent to membership in the enumerated open union. This is semidecidable at rational inputs, and the centers with arbitrarily large repetition index reduce halting to it.
\end{proof}

\section{Computational content of stability}\label{sec:moduli}

The exponential bound above capacity has an effective constant. A different question asks how close a nearly optimal code must be to the set of optimizing payload rates. Consider the \emph{fixed} graph of Theorem~\ref{th:universal}, with the convexified relation $P$ used in its proof. Fix a rational $0<s<1$ and write $K=P_s$ for the set of scaled payloads of maximizing rates. This is a nonempty effectively closed compact convex subset of the unit cube. In this section all distances use the maximum norm. A Hausdorff name of $K$ gives a finite nonempty rational set of Hausdorff distance less than $2^{-n}$ from $K$ on each input $n$.

Call a sequence of positive rationals $\epsilon_n$ a \textbf{stability modulus} if at every block length $m$ the following holds for every code of simultaneous success probability $\pi$ and rates $r$:
\[
 B_s(r)>C(s)-\epsilon_n,\qquad \pi>2^{-m\epsilon_n}
 \quad\Longrightarrow\quad
 \operatorname{dist}(b r_Z,K)<2^{-n}.
\]
Its restriction to binary linear zero-error codes is called a linear modulus. The parameter $\epsilon_n$ controls both the score tolerance and a success exponent. The payload is measured before taking a limit.

\begin{theorem}\label{th:modulus}
For any oracle the following three tasks are equivalent in computability, uniformly in the rational bonus.

\begin{enumerate}
\item Approximate $K$ in Hausdorff distance by finite rational sets to arbitrary precision.
\item Produce some linear modulus.
\item Produce some stability modulus for unrestricted codes.
\end{enumerate}

\end{theorem}

The equivalence means that a solution to any one problem, supplied as a procedure for the indicated object, can be used to produce a solution to either other problem. It does not imply there is any particular fastest modulus.

\subsection{Recovering the set from a linear modulus}

Given $n$, enumerate all binary linear zero-error codes of score greater than $C(s)-\epsilon_{n+2}$. This uses only finite tests and rational comparisons. List the scaled payloads as centers of open balls of radius $2^{-n-1}$. They cover $K$, by approximation of every optimizer in the closed linear rate region. Each listed center lies within $2^{-n-2}$ of $K$. We can recognize when a finite list covers $K$ by adjoining boxes from the enumerated complement and checking for a finite cover of the cube. Such checks use only rational endpoints. The centers then approximate $K$ within $2^{-n}$. This proves the implication from 2 to 1. The implication from 3 to 2 is immediate.

\subsection{Finite certificates near the optimal face}

For the converse we retain the penalties from the two parts of the construction. A normalized spanning arrangement in core one has rank vector $d$ of total rank one. Write $x(d)$ for the $k$ singleton ranks of its payload and put
\[
                   g(d)=s^2/(2b)-L(d)-s d_X .
\]
Here $X$ is the label of $V_X$ in the channel transfer. By~\eqref{eq:gap}, $g(d)\ge\Gamma(d)$. The data of the construction, including $s$, are fixed rational parameters in the following search.

For any finite union $O$ of open rational boxes containing $K$ we can find a positive rational $a$ such that
\[
                    g(d)<a\quad\Longrightarrow\quad b x(d)\in O       \tag{S1}
\]
for every finite spanning arrangement. Here is an explicit search by finite inequalities.

\begin{enumerate}
\item Use the compact polytope of normalized monotone submodular functions of total rank one and impose
\[
   g\ge\Gamma\ge\Delta\ge0,\qquad g\le2^{-j},\qquad b x(d)\notin O.
\]
For the last requirement take $O$ open in ambient space. Nonmembership is a finite union of closed rational polyhedral conditions.
\item Include all registers for the spatial tree through depth $j$, with one nonnegative potential for each nonnegative control and the frame sum as upper bound. At the root impose the empty-word readout identities. Retain the balances (D4) and caps below depth $j$ with the additive bounds $p_1(n)\Delta$ at depth $n$. Use only valid words, whose types and child indices are decidable by the prescribed algorithm. The bounds already include the errors from the type checks and arithmetic controls. The variable $Y$ is the signed combination of the two registers used to store it.
\item For every word through depth $j$ run its exclusion test for $j$ steps or until halting. Include the entry comparison and the step inequalities~\eqref{eq:instruct} on these paths, with a terminal zero test if reached. Each uses its actual occupied union length, with $3\Delta$ for the entry comparison. Increase the window to include all these paths and all the type checks above when applying the result to an actual arrangement. Extra copies of potentials can be retained or identified for identical configurations.
\item Increase $j$ until this finite system is infeasible. This is decidable by rational linear elimination. Every actual normalized arrangement outside $O$ with $g\le2^{-j}$ supplies a feasible assignment. Thus $a=2^{-j}$ works upon termination.
\end{enumerate}

If the search did not terminate, take a subsequence converging on every finite set of coordinates by diagonal compactness, using the bound on the frame sum. The limit satisfies $g=\Gamma=\Delta=0$ and all local equations, with zero mass at each forbidden word by propagation along its finite rejecting path. The normalization and evidence identities hold on the entire submodular polytope at zero cost, so $M_0=1/b$. The resulting cylinder measure gives (D5). Its expected gap is zero. Since $D(x)=x^2/2$, the pointwise gap is $(x-s)^2/2$, forcing address $s$ almost surely. The payload mean belongs to the convex compact section $K$. This contradicts the closed nonmembership constraint. In particular one need not decide whether every point of these relaxations is realizable by subspaces.

\subsection{Producing the modulus}

With a Hausdorff name, obtain an approximation to $K$ within $2^{-n-4}$ and let $O$ be the union of open boxes of radius $2^{-n-2}$ about the approximating points. This covers $K$ and lies within $2^{-n-1}$ of it. Find $a$ by (S1).

Write $K_0$ for the constant called $K$ in \eqref{eq:balance}, $p$ for the number of cores and $C_*$ for its copy constant. If both antecedents of the stability condition hold with tolerance $\epsilon$, that bound before dropping the penalties gives
\[
 \frac1p\sum_i g(d_i)+\frac1{2m}\sum_i E_i < (1+K_0)\epsilon ,
\]
where $d_i$ are now normalized by $m$ and $E_i$ are the unnormalized nonnegative penalties of Section~\ref{sec:objective}. Also
\[
              \|b r_Z-b x(d_1)\|_\infty\le b C_* E_1/m.
\]
Choose $\epsilon>0$ rational so that $p(1+K_0)\epsilon<a$ and $2bC_*(1+K_0)\epsilon<2^{-n-1}$. This proves the implication from 1 to 3.

The strict score and probability comparisons are used in forming the strict inequality before choosing $\epsilon$. The two error contributions to the payload distance are then each less than $2^{-n-1}$. This finishes the proof of Theorem~\ref{th:modulus}.

\begin{corollary}
Even in dimension one every computably enumerable Turing degree is the least degree sufficient to produce a stability modulus at some rational bonus on this one graph.
\end{corollary}
\begin{proof}

The rational realization follows from Theorem~\ref{th:universal}. For any computably enumerable set $W$ use the interval
\[
             K=[0,1-\sum_{e\in W}2\cdot4^{-e-1}].
\]
A Hausdorff name computes the right endpoint and conversely. The endpoint computes $W$ by successive digit separation, since the sum of all later weights is a third of the current one. Conversely $W$ computes the endpoint by truncation. Thus every modulus computes $W$ and some unrestricted modulus is computable from $W$. In particular there is a single rational bonus on a fixed channel for which even every linear modulus computes the halting set.

\end{proof}

\section{Arithmetic on one entire capacity curve}\label{sec:arithmetic}

The preceding examples kept the optimum elementary and placed complex information in the optimizers. We next prescribe arithmetic properties of the optimum itself.

\begin{theorem}

Every polynomial-time computable real in $[0,1]$ occurs up to an integer shift and a positive integer denominator as the \emph{unweighted} sum capacity of such a graph. More strongly, for any $\Sigma^0_2$ subset $S$ of the rational points of $[0,1]$, there is a single such graph with a strictly convex capacity curve extending to an entire function and satisfying the following.

\begin{itemize}
\item Its value at a rational bonus is rational exactly on $S$.
\item The values at \emph{all} remaining rational bonuses form an algebraically independent family over the rationals, each member a Liouville number.
\end{itemize}

\end{theorem}

In particular the rationality and algebraicity tests on one fixed channel can both be $\Sigma^0_2$-complete, even with a polynomial-time capacity function. For a computable curve these upper bounds follow by guessing a nonzero integer polynomial (linear for rationality) and checking that evaluation at the value is zero, a universal precision test.

\begin{proof}

For the first assertion take $f$ constant. For the others enumerate the rationals in $[0,1]$ without repetitions as $s_1,s_2,\ldots$, in order of denominator and then numerator. The first $n$ are obtainable in time polynomial in $n$ and have denominators at most $n+1$. Write $s_i\in S$ as $\exists k\,\forall t\,R(i,k,t)$ for a computable predicate $R$. Generate at most one update index $i_n\le n$ at stage $n$, with no index at idle stages, so each $i$ is updated finitely often exactly if $s_i\in S$. For each $i$ test candidates $k$ in order, searching for a violation, issuing an update on each violation before proceeding to the next candidate. Interleave these processes by single machine steps, revisiting each infinitely often and starting none before its index. Such a schedule has polynomial simulation cost through stage $n$, regardless of the running time for a full predicate evaluation.

At an update put
\[
           P_n(z)=\prod_{\substack{j\le n\\ j\ne i_n}}(z-s_j)^2,
\]
and put $P_n=0$ on idle stages. Define
\[
 f(z)=\frac{1+z+z^2}{8}
       +\sum_{n\ge1}2^{-(n+8)!}P_n(z).                                    \tag{D9}
\]
On every bounded disk the product grows at most exponentially, so the series is entire. On $[0,1]$ the absolute values of the products and their first two derivatives are bounded by $(2n+1)^2$ by the product rule. The perturbation and both derivatives thus have absolute values below $1/16$ by comparison with a geometric series. This gives strict convexity and the required range, monotonicity and Lipschitz condition. To precision $2^{-m}$ only terms with $(n+8)!\le m+2$ need be retained on the unit interval. Their exact evaluations at a dyadic point have polynomial bit cost in $m$ and the input length. Thus Theorem~\ref{th:main} applies.

At $s_i$ only the terms before $i$ and updates of $i$ can contribute. Each such update contributes strictly positively. In particular members of $S$ have rational values. For a finite tuple of distinct remaining points, let $v_n$ be the vector of truncated values through stage $n$ and $v$ its limit. Write $L_n=(n+8)!$. A common denominator for $v_n$ is at most $2^{L_n+O(n^2\log(n+2))}$, by clearing all ordinary rational factors term by term, with the constant depending on the tuple. Also
\[
                     \|v-v_n\|_\infty\le 2^{1-L_{n+1}} .
\]
If a nonzero integer polynomial $Q$ vanishes at $v$, choose one of least total degree. Then $Q(v_n)=0$ for every sufficiently large $n$. Indeed the upper bound by a constant times the tail is eventually below the smallest possible nonzero absolute value from the denominator raised to $\deg Q$. For every coordinate $i$ in the tuple, infinitely many successive pairs $v_{n-1},v_n$ differ in precisely that coordinate, by a strictly positive amount. The difference quotients show that every partial derivative of $Q$ vanishes at $v$. At least one derivative is nonzero as a polynomial, a contradiction. This proves algebraic independence. The same tail bounds, with strictly positive tails at each of the selected points, prove the Liouville assertion. The rational affine output transformation $f\mapsto A+f/b$ preserves all these conclusions.

\end{proof}

It may be useful to make the quantifier in the algebraic independence statement explicit. One chooses any finite list of distinct rational points outside $S$ and then any polynomial over $\mathbb Q$ in that many indeterminates. Clearing the polynomial denominators gives the integer relation considered in the proof. The infinitely many single-coordinate updates are available separately for each point beyond the largest index of the list. This is what rules out polynomial relations involving several sampled values. Merely knowing that each value is a Liouville number would not suffice.

\begin{corollary}
There are sparse binary channels as in Theorem~\ref{th:main} for which the capacity function on the bonus interval is entire and transcendental over $\mathbb R(s)$. Their limiting rate regions in all four models fail to be semialgebraic.
\end{corollary}
\begin{proof}
Take $S$ empty. An entire function algebraic over $\mathbb R(s)$ must be a polynomial. Indeed on the complement of a large disk the leading coefficient of an algebraic equation has no zeros and the polynomial root bound gives growth at most a fixed power of $|s|$. Cauchy's estimates imply polynomiality. Values of a polynomial at rational arguments lie in the field generated over $\mathbb Q$ by its finitely many coefficients, which has finite transcendence degree. This contradicts the independence just proved.

If a compact rate region were semialgebraic, its maximum as a function of $s$ would have a semialgebraic graph by quantifier elimination over real closed fields \cite{BCR}. In a Boolean description by signs of finitely many nonzero polynomials, each graph point must lie on the zero set of at least one polynomial. Otherwise all the signs would be locally constant and the graph would contain a nonempty open disk. The product therefore vanishes on the graph. The identity theorem extends this polynomial relation to the entire function, giving the required contradiction.
\end{proof}

\section{Prescribed corners and finite-length behavior}\label{sec:corner}
\begin{theorem}

On a different single channel the test for a corner of the capacity curve at a rational bonus in $(0,1)$ can be $\Sigma^0_2$-complete. In fact the corner set can be any prescribed $\Sigma^0_2$ subset of those rationals, with no irrational corners. The capacity curve remains polynomial-time computable.

\end{theorem}
\begin{proof}

Write the specified set as $\{s_i : \exists j\ge1,\ \text{machine }(i,j)\text{ never halts}\}$ for a uniform machine, taking just the interior rationals. If it halts after $t$ steps put $a_{ij}=2^{-t}$, otherwise put $a_{ij}=0$. Let
\[
 g_a(x)=\frac{1}{2a}\int_{-a}^a (x-z)_+\,dz\quad(a>0),\qquad
 g_0(x)=x_+,
\]
\[
 f(s)=\sum_{i,j\ge1}2^{-i-j-2}g_{a_{ij}}(s-s_i).
\]
The summands before weighting are convex, nondecreasing, 1-Lipschitz and bounded by two on the argument range. Their weights sum to $1/4$, so $f$ takes values in $[0,1]$ and is $1$-Lipschitz. For dyadic evaluation to error $2^{-m}$ truncate both indices and the number of simulated steps at $m+5$, using zero width for undecided cases. The geometric tails and the uniform bound $|g_a-g_0|\le a$ justify that precision. Positive-width terms have piecewise quadratic rational formulas and are continuously differentiable. The computation has polynomial cost. By summable domination of difference quotients the derivative jump at $s_i$ is precisely $\sum_{j:a_{ij}=0}2^{-i-j-2}$, and there are no other interior jumps. Apply Theorem~\ref{th:main}. For any computable convex curve the jump at a rational interior argument is uniformly upper semicomputable, by decreasing differences of right and left secants. Strict positivity therefore has a $\Sigma^0_2$ test.

\end{proof}

\subsection{What a finite block can see}

There is a quantitative restriction on how quickly a finite block can realize a strictly curved capacity profile. For a channel constructed in Theorem~\ref{th:main}, let $C_m(s)$ be the normalized optimum over all zero-error codes of length $m$. It equals the binary linear optimum. Every such code gives an affine function with slope in $\{0,1/m,\ldots,1\}$ and intercept in $m^{-1}\mathbb Z$. The upper envelope of these lines has at most $m+1$ affine pieces. Every line is bounded above by $C$, by repetition. We record two consequences.

\begin{proposition}
For a channel of Theorem~\ref{th:main}, $C_m$ converges uniformly to $C$. If $C(s)=A+s^2/(2b)$, then
\[
 \max_{0\le s\le1}(C(s)-C_m(s))\ge\frac{1}{8b(m+1)^2}.
\]
At an interior parameter with $C$ differentiable, exact equality $C_m(s)=C(s)$ implies that both $mC'(s)$ and $m(C(s)-sC'(s))$ are integers. In particular no finite length attains the quadratic optimum at an irrational bonus.
\end{proposition}
\begin{proof}
Given a positive tolerance, take a sufficiently fine finite mesh in $s$. At each mesh point a finite linear code approaches the limiting optimum to within that tolerance. For every sufficiently large length, repeat the corresponding code as often as fits and pad with idle positions. There are finitely many chosen codes, so the losses can be made uniformly smaller than one more tolerance on the mesh. The Lipschitz bounds on $C_m$ and $C$ give uniform convergence.

In the quadratic case one affine piece of $C_m$ has length at least $1/(m+1)$. On an interval of length $l$ where the lower profile is affine, the average of the endpoint gaps exceeds the midpoint gap by $l^2/(8b)$. The midpoint gap is nonnegative. Finally, a maximizing affine line touching a differentiable upper function at an interior point must have the same slope there. The grid of intercepts and slopes gives the two integrality conclusions.
\end{proof}

The finite-length statements and the limiting realization therefore describe different aspects of the same channel. At each length even an unrestricted zero-error code is bounded by a maximum of finitely many linear objectives. The limit can exhibit prescribed irrational values, infinitely many corners, and a continuum of different optimal projections. These effects arise while both the degree and the depth of the network remain bounded.


\begin{thebibliography}{99}
\small
\bibitem{Billingsley}
P. Billingsley, \emph{Probability and Measure}, 3rd ed., Wiley, 1995.

\bibitem{BKL}
A. Blasiak, R. Kleinberg and E. Lubetzky, Lexicographic products and the power of non-linear network coding, \emph{52nd IEEE Symposium on Foundations of Computer Science} (2011), 609--618. \arx{1108.2489}.

\bibitem{BCR}
J. Bochnak, M. Coste and M.-F. Roy, \emph{Real Algebraic Geometry}, Ergebnisse der Mathematik und ihrer Grenzgebiete 36, Springer, 1998.

\bibitem{CG}
T. H. Chan and A. Grant, Network coding capacity regions via entropy functions, \emph{IEEE Trans. Inform. Theory} 60 (2014), 5347--5374. \arx{1201.1062}.

\bibitem{ChenBag}
R. Chen, Undecidability of bag query containment and unconditional linear information inequalities, preprint (2026). \arx{2612.24918}.

\bibitem{Chen}
R. Chen, Universal linear images of entropy and rank cones, preprint (2026). \arx{2612.24922v1}. We use Lemmas 2 and A, including the finite model in Section 2.4. See also Theorem 7 there.

\bibitem{CT}
T. M. Cover and J. A. Thomas, \emph{Elements of Information Theory}, 2nd ed., Wiley, 2006.

\bibitem{DFZ}
R. Dougherty, C. Freiling and K. Zeger, Insufficiency of linear coding in network information flow, \emph{IEEE Trans. Inform. Theory} 51 (2005), 2745--2759. \href{https://doi.org/10.1109/TIT.2005.851744}{doi:10.1109/TIT.2005.851744}.

\bibitem{DFZrank}
R. Dougherty, C. Freiling and K. Zeger, Linear rank inequalities on five or more variables, preprint (2009). \arx{0910.0284}.

\bibitem{DFZrate}
R. Dougherty, C. Freiling and K. Zeger, Achievable rate regions for network coding, \emph{IEEE Trans. Inform. Theory} 61 (2015), 2488--2509. \arx{1311.4601}.

\bibitem{Ranks}
D. Ganz, Universality and strict positivity in linear rank cones, preprint (2026). \hex{2612.03089v1}.

\bibitem{Receiver}
D. Ganz, Universal optimal rate sets by changing one receiver price, preprint (2026). \hex{2612.09428v1}.

\bibitem{Gilbert}
E. N. Gilbert, A comparison of signalling alphabets, \emph{Bell System Technical Journal} 31 (1952), 504--522.

\bibitem{GGMT}
W. T. Gowers, B. Green, F. Manners and T. Tao, On a conjecture of Marton, \emph{Ann. of Math.} 201 (2025), 515--549. Theorem numbering refers to \arx{2311.05762v2}.

\bibitem{GrenfellZ}
M. Grenfell, Noncomputable sum capacity of a deterministic Z-interference channel, preprint. \hex{2701.00543v1}.

\bibitem{GrenfellHalf}
M. Grenfell, Scalar interference and the decision boundary at half a degree of freedom, preprint. \hex{2701.00551v1}.

\bibitem{Grenfell}
M. Grenfell, Enforcing linear rank in an unrestricted binary channel, preprint (2027). \hex{2701.01947v1}.

\bibitem{Jafar}
S. A. Jafar, Topological interference management through index coding, \emph{IEEE Trans. Inform. Theory} 60 (2014), 529--568. \arx{1301.3106}.

\bibitem{KK}
O. Kosut and J. Kliewer, Strong converses are just edge removal properties. \arx{1706.08172v4}.

\bibitem{Rockafellar}
R. T. Rockafellar, \emph{Convex Analysis}, Princeton Mathematical Series 28, Princeton University Press, 1970.

\bibitem{Rogers}
H. Rogers, Jr., \emph{Theory of Recursive Functions and Effective Computability}, MIT Press, 1987.

\bibitem{Soare}
R. I. Soare, \emph{Recursively Enumerable Sets and Degrees}, Perspectives in Mathematical Logic, Springer, 1987.

\bibitem{Stotz}
D. Stotz and H. B\"olcskei, Characterizing degrees of freedom through additive combinatorics, \emph{IEEE Trans. Inform. Theory} 62 (2016), 6423--6435. \arx{1506.01866}.

\bibitem{Sun}
H. Sun, Linear rank cones are not polyhedral, preprint (2026). \arx{2612.07556}.

\bibitem{Tao}
T. Tao, Sumset and inverse sumset theory for Shannon entropy, \emph{Combin. Probab. Comput.} 19 (2010), 603--639. \arx{0906.4387}.

\bibitem{Weihrauch}
K. Weihrauch, \emph{Computable Analysis}, Springer, 2000.
\end{thebibliography}
\end{document}